\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,xurl}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\usetikzlibrary{arrows.meta,patterns,decorations.pathmorphing}
\definecolor{provedG}{HTML}{15803D}
\definecolor{provedGfill}{HTML}{86EFAC}
\definecolor{priorG}{HTML}{059669}
\definecolor{priorGfill}{HTML}{D1FAE5}
\definecolor{exclR}{HTML}{DC2626}
\definecolor{exclRfill}{HTML}{FCA5A5}
\definecolor{openGr}{HTML}{E2E8F0}
\definecolor{openGrE}{HTML}{64748B}
\definecolor{accB}{HTML}{1D4ED8}
\definecolor{accBfill}{HTML}{BFDBFE}
\definecolor{accA}{HTML}{D97706}
\definecolor{accAfill}{HTML}{FDE68A}
\definecolor{inkD}{HTML}{111827}
\definecolor{inkM}{HTML}{4B5563}

\hypersetup{
  pdftitle={Particles Proven to Scatter in 3D Ising Field Theory},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\numberwithin{equation}{section}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\allowdisplaybreaks[2]

\title[Particles Proven to Scatter in 3D Ising Field Theory]{Particles Proven to Scatter in 3D Ising Field Theory}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25446360}{December 20, 2026, 10:02 UTC}\footnotemark[1]\;\textperiodcentered\;\href{https://mathpreprints.org/KIWNZ.UBBDM}{mathpreprints.org/KIWNZ.UBBDM}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that particles scatter in the three-dimensional Ising field
theory. This theory is the massive scaling limit of the nearest-neighbor
Ising ferromagnet on the cubic lattice, approached from high temperature
at zero field, and it describes relativistic quantum particles in two
space dimensions. The particles were constructed before, but it was open
whether they interact. We show that two of the lightest particles can come
in along any prescribed nonempty open set of directions and leave along any
other, with nonzero amplitude, at energies arbitrarily close to the
smallest energy of a pair. In this dimension, scattering was known for some
weakly interacting fields. We do not assume that the interaction is weak.
We also prove that, among the states that change sign under the
spin flip, all masses below three times the smallest mass are isolated. The
proof combines a strict inequality for Ising correlations with analytic
continuation to the scattering amplitudes.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/KIWNZ.UBBDM}{mathpreprints.org/KIWNZ.UBBDM} and \href{https://github.com/david44hello/paper_3d-ising-nontrivial-scattering/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-20, 10:02 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25446360}{doi:10.5281/zenodo.25446360} (latest \href{https://doi.org/10.5281/zenodo.25446359}{25446359}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-nontrivial-scattering/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 11:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25448736}{doi:10.5281/zenodo.25448736} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-nontrivial-scattering/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 05:54 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25548885}{doi:10.5281/zenodo.25548885} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-nontrivial-scattering/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}\url{https://github.com/david44hello/paper_3d-ising-nontrivial-scattering/tree/main/lean}}

\section{Introduction}\label{sec:setup}

Consider a three-dimensional Ising magnet slightly above its critical
temperature. Its spins are correlated over a long but finite distance.
We measure lengths in units of this distance and let the temperature
decrease to its critical value. The spins then converge to a random field
on $\R^3$ \cite{Hot}. If we read one of the three directions as imaginary
time, this field describes a relativistic quantum theory in two space
dimensions. The theory has particles, and the lightest one has a mass
$m>0$, which is the rate at which the correlations of the field decay
\cite{Goel211}.

\suppressfloats[t]
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.8mm]}]
\newcommand{\collision}[3]{%
  \begin{scope}[shift={(1.95,#1)}]
  \draw[inkM,thin] (0,0) circle (1.5);
  \foreach \ang in {78,258}{
    \draw[#3,line width=3.8pt] (\ang-16:1.5) arc (\ang-16:\ang+16:1.5);
    \draw[#2,->] (\ang:0.26) -- (\ang:2.2);}
  \foreach \ang in {12,192}{
    \draw[accB,line width=3.8pt] (\ang-16:1.5) arc (\ang-16:\ang+16:1.5);
    \draw[accB,line width=1.2pt,->] (\ang:2.3) -- (\ang:0.26);
    \fill[accB] (\ang:1.95) circle (0.15);}
  \node[accB] at (12:2.6) {in}; \node[accB] at (192:2.6) {in};
  \end{scope}}
\newcommand{\massframe}{%
  \draw[inkM] (0,0.55) rectangle (8.6,1.2); \draw[inkM] (0,-0.5) rectangle (8.6,0.15);
  \draw[inkM,thin] (4.3,0.55) -- (4.3,1.2) (2.15,-0.5) -- (2.15,0.15) (4.3,-0.5) -- (4.3,0.15) (6.45,-0.5) -- (6.45,0.15);
  \draw[inkD,->] (0,-0.82) -- (8.95,-0.82) node[right,inner sep=2pt] {mass};
  \foreach \xx/\lab in {0/0,2.15/m,4.3/2m,6.45/3m}{\draw[inkD] (\xx,-0.75) -- (\xx,-0.89) node[below,inner sep=1pt] {$\mathstrut\lab$};}
  \node[inkM] at (4.3,1.55) {possible masses};
  \node[left] at (-0.15,0.875) {even}; \node[left] at (-0.15,-0.175) {odd};
  \node[circle,fill=inkD,inner sep=0pt,minimum size=2mm] at (0,0.875) {}; \node[circle,fill=priorG,inner sep=0pt,minimum size=2.8mm] at (2.15,-0.175) {};}
\node[right,font=\small\bfseries,inner sep=0pt] at (-0.75,7.9) {Previously known};
\collision{5.5}{openGrE,line width=1.2pt,dashed}{openGrE!50}
\node[openGrE,font=\large\bfseries] at (2.85,7.5) {?}; \node[openGrE,font=\large\bfseries] at (1.05,3.5) {?};
\begin{scope}[shift={(5.95,5.5)},xscale=0.907]
  \fill[exclRfill!45] (0,0.55) rectangle (4.3,1.2);  \fill[priorGfill] (4.3,0.55) rectangle (8.6,1.2);
  \fill[pattern=north east lines,pattern color=priorG] (4.3,0.55) rectangle (8.6,1.2);
  \fill[exclRfill!45] (0,-0.5) rectangle (2.15,0.15); \fill[priorGfill] (2.15,-0.5) rectangle (4.3,0.15);
  \fill[openGr] (4.3,-0.5) rectangle (6.45,0.15);     \fill[priorGfill] (6.45,-0.5) rectangle (8.6,0.15);
  \fill[pattern=north east lines,pattern color=priorG] (6.45,-0.5) rectangle (8.6,0.15);
  \node at (2.15,0.875) {none}; \node at (1.075,-0.175) {none};
  \node at (3.3,-0.175) {isolated};
  \node[fill=priorGfill,inner sep=1.5pt] at (6.45,0.875) {continuum};
  \node[fill=priorGfill,inner sep=1.5pt] at (7.525,-0.175) {continuum};
  \node[openGrE,font=\large\bfseries] at (5.375,-0.175) {?};
  \massframe
\end{scope}
\node[right,font=\small\bfseries,inner sep=0pt] at (-0.75,2.45) {This paper};
\collision{0}{provedG,line width=2.4pt}{provedG}
\node[provedG,font=\bfseries] at (3.0,1.98) {out}; \node[provedG,font=\bfseries] at (0.9,-1.98) {out};
\begin{scope}[shift={(5.95,0)},xscale=0.907]
  \fill[exclRfill!45] (0,0.55) rectangle (4.3,1.2);  \fill[priorGfill] (4.3,0.55) rectangle (8.6,1.2);
  \fill[pattern=north east lines,pattern color=priorG] (4.3,0.55) rectangle (8.6,1.2);
  \fill[exclRfill!45] (0,-0.5) rectangle (2.15,0.15); \fill[priorGfill] (2.15,-0.5) rectangle (4.3,0.15);
  \fill[provedGfill] (4.3,-0.5) rectangle (6.45,0.15); \fill[priorGfill] (6.45,-0.5) rectangle (8.6,0.15);
  \fill[pattern=north east lines,pattern color=priorG] (6.45,-0.5) rectangle (8.6,0.15);
  \node at (2.15,0.875) {none}; \node at (1.075,-0.175) {none};
  \node at (3.3,-0.175) {isolated};
  \node[font=\small\bfseries] at (5.375,-0.175) {isolated};
  \node[fill=priorGfill,inner sep=1.5pt] at (6.45,0.875) {continuum};
  \node[fill=priorGfill,inner sep=1.5pt] at (7.525,-0.175) {continuum};
  \massframe
\end{scope}
\end{tikzpicture}
\caption{The zero-field thermal scaling limit. On the left, two of the lightest particles, of mass $m$, collide, seen from
above in their center-of-mass frame. They come in through the blue pair of arcs, and without interaction they would leave
through the same pair. We prove that they can leave through any other pair of opposite arcs, at energies as close to
$2m$ as we like (Theorem~\ref{thm:main}). On the right are the masses of the even and the odd states, where odd states
change sign under the spin flip (Proposition~\ref{prop:oddspectrum} and Corollary~\ref{cor:thresholds}): none in the red
parts, only isolated ones in the plain green parts, and a continuum in the hatched parts. The black dot is the vacuum, and the
green dot is the lightest particle. The upper panel follows from~\cite{Goel211}, except for the lower bound $2m$ on the even
masses, which was known on the lattice~\cite{Matos,OV}.}
\label{fig:result}
\end{figure}

Do these particles interact? Two of them could pass through each other,
as free particles do, or they could collide and leave in new directions.
We prove that such collisions have nonzero amplitude at energies as close
as we like to $2m$, the smallest energy of a pair
(Figure~\ref{fig:result}).

For a quantum field theory, this is what it means to be interacting. This is
stronger than saying that the field is not Gaussian. The square of a free field,
for example, has nonzero higher cumulants, and yet the particles that it
describes never influence each other. We therefore have to follow the
particles themselves, from the distant past to the distant future.

\subsection*{The scaling limit}
We consider the nearest-neighbor Ising model on $\Z^3$ at zero magnetic
field, whose finite-volume weight is proportional to
$\exp(\beta\sum_{\langle i,j\rangle}\sigma_i\sigma_j)$, where
$\sigma_i\in\{-1,1\}$ and each unoriented bond occurs once.
We take the infinite-volume state and let $\beta\uparrow\beta_c$
from the disordered phase. Write
\[
 G_\beta(i)=\E_\beta[\sigma_0\sigma_i],\quad
 \chi=\sum_i G_\beta(i),\quad
 \xi^2=\frac{\sum_i |i|^2G_\beta(i)}{6\chi},\quad
 R=\lfloor\xi+1/2\rfloor,\qquad S=(R^3\chi)^{1/2}.
\]
Tested against a Schwartz function $f$, the spin field $\phi$ is the limit of
$S^{-1}\sum_i f(i/R)\sigma_i$.
We use the limit of \cite{Hot} in the formulation of
\cite[Theorems 1.1 and 2.1, Sec.~5]{Goel211}, at zero field.
These inputs give convergence of joint moments, a local scalar
Wightman reconstruction with unique vacuum and positive mass gap
$m$, and an isolated mass-$m$ pole of the spin with residue $Z>0$.
The Hilbert space of the quantum theory carries a nonnegative energy
operator $H$, which generates the translations in imaginary time, and a
spatial momentum operator $\mathbf P$. The invariant mass is
$(H^2-|\mathbf P|^2)^{1/2}$, so a particle of mass $\lambda$ with momentum
$p$ has energy $\sqrt{\lambda^2+|p|^2}$.

\subsection*{The theorem}
Let $\mathcal K$ be the closed span of the mass-$m$ projection of the
one-spin space. These are the states of one lightest particle, as
the spin field creates it from the vacuum. This specifies a scalar
particle even if there are other particles of that mass.
Haag and Ruelle \cite{Haag,Ruelle} showed how to construct states that
look like free particles in the distant past or in the distant future.
Let $W_-,W_+$ be the incoming and outgoing Haag--Ruelle isometries of
\cite[Proposition 5.4]{Goel211}, restricted to the symmetric Fock
space over $\mathcal K$.
For two-particle wave packets $f$ and $g$, the state $W_-f$ looks like the free
packet $f$ in the distant past, and $W_+g$ looks like $g$ in the distant future.
So $\langle W_+g,W_-f\rangle$ is the amplitude for $f$ to turn into $g$. Without
interaction it would be $\langle g,f\rangle$.

\begin{theorem}\label{thm:main}
There exist two-particle wave packets $f,g$ over $\mathcal K$ with
\[
 \langle W_+g,W_- f\rangle-\langle g,f\rangle\ne0 .
\]
Such packets can be taken with total spatial momentum arbitrarily
close to zero and energies in any sufficiently near-threshold open
interval above $2m$. The incoming and outgoing directions of
relative momentum in the center-of-mass frame can be restricted
to any two prescribed nonempty open arcs, with directions understood
up to exchange of the two particles.
\end{theorem}

If the two arcs stay disjoint even after we exchange the two particles, then
$\langle g,f\rangle=0$. The particles then leave in directions that free
particles with the same incoming packet would not take. The theorem says that suitable packets exist
in the prescribed arcs. It does not give a cross section at every definite
momentum, and it does not describe every state of the theory. In
particular, we do not assume that the scattering states span the whole
Hilbert space (asymptotic completeness).

On the way we locate the thresholds of the mass spectrum. The spin flip
$\sigma\mapsto-\sigma$ splits the states into an even and an odd sector,
and the lightest particle is odd. Apart from the vacuum there are no even
masses below $2m$, and below $3m$ the odd masses are isolated and have
finite multiplicity (Proposition~\ref{prop:oddspectrum}). Scattering states
fill the masses from $2m$ on in the even sector and from $3m$ on in the odd
sector, so the continuous spectrum starts exactly there
(Corollary~\ref{cor:thresholds}).

\subsection*{What was known}
Nontrivial scattering has been proved before for theories that are small
perturbations of a free one. In two space-time dimensions, this was done
for weakly coupled $P(\varphi)_2$ models by Osterwalder and
S\'en\'eor~\cite{OSe} and by Eckmann, Epstein and Fr\"ohlich~\cite{EEF}.
In three space-time dimensions, which is the case of this paper,
Constantinescu~\cite{Constantinescu} showed that the weakly coupled
$\varphi^4$ model has a scattering matrix different from $1$, and Eckmann and
Epstein~\cite{EE} showed that perturbation theory is asymptotic to its
matrix elements. All of these results are for small coupling. The Ising
limit has no coupling constant that we could make small, so we need
a different source of information. We take it from inequalities for random
currents, which write the spin correlations as weighted sums over
multigraphs on the lattice~\cite{Aizenman}.

The dimension matters as well. The corresponding limit of the planar Ising
model is known exactly, and there $N$ particles scatter only by the sign
$(-1)^{N(N-1)/2}$ \cite{SMJ}, \cite[Eq.~(5.1)]{BNNPSW}. In one space
dimension, two particles of equal mass keep the same pair of momenta in an
elastic collision, so there is no new direction to take. In four
dimensions, the scaling limits of the critical Ising model are
Gaussian~\cite{ADC}.

For the three-dimensional Ising model, the particles and both
isometries were constructed in~\cite{Goel211}, where it remained open whether
the isometries differ. Matos~\cite{Matos} numerically estimated the forward
amplitude (the amplitude with no change of direction) from screening masses with periodic and twisted boundary
conditions. The value found there, at the energy $\sqrt2\,m$, is negative.
This agrees with Proposition~\ref{prop:strict}, which proves the negative
sign of the forward amplitude at all energies between $0$ and $2m$.

Two of our tools have a history of their own. In the even sector, Ott and
Velenik~\cite{OV} proved on the lattice for every $\beta<\beta_c$ that
correlations decay at exactly twice the rate of the spin correlation, and
Appendix~C of~\cite{Matos} explains the bound $2m$ by ferromagnetic
inequalities. We need this bound uniformly on wide spatial tori, and we prove
it in this form in Section~\ref{sec:oddthreshold}. There, a spin flip in the trace also gives
access to the odd sector. In
Section~\ref{sec:bound} we start from an inequality of
Huang~\cite[Eq.~(2.13)]{Huang} for four currents that meet at one site.
When we drop the exponential weights, our bound
reduces to Theorem~1.1 of~\cite{Bubble}, up to the constant. What is new is that it
survives when we push these weights to the mass shell of all four particles.

\subsection*{How the proof works}
Suppose that nothing scatters. We look at one function of the energy $z$
just above and just below the threshold $2m$, and we find a contradiction
(Figure~\ref{fig:plane}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.8mm]}]
\fill[accBfill!55] (-2.6,0) arc (180:0:2.6) -- cycle;
\draw[accB!70,thin,dashed] (-2.6,0) arc (180:0:2.6);
\draw[inkD,->] (-6.6,0) -- (6.9,0) node[below left,inner sep=4pt] {$\operatorname{Re}z$};
\draw[inkD,line width=1.6pt,decorate,decoration={zigzag,segment length=2.4mm,amplitude=0.7mm}] (0,0) -- (5.2,0);
\draw[inkD] (0,0.12) -- (0,-0.12) node[below,inner sep=4pt] {$2m$};
\node[below,inner sep=5pt] at (4.2,-0.05) {cut};
\draw[exclR,line width=3pt] (0.8,0.22) -- (2.0,0.22);
\node[exclR,above right,align=left,inner sep=2pt] at (2.85,0.6) {$0$ on $I_0$, if nothing scatters\\ {\hypersetup{linkcolor=exclR}(Proposition~\ref{prop:lszphysical})}};
\draw[exclR,thin] (2.85,0.8) -- (2.08,0.3);
\draw[accB,line width=1.6pt,->] (1.4,0.42) .. controls (1.2,2.25) and (-1.35,2.25) .. (-1.5,0.22);
\node[accB,align=center] at (0,1.1) {continue};
\filldraw[fill=provedG,draw=provedG] (-1.5,0) circle (0.12);
\node[provedG,above left,align=right,inner sep=2pt] at (-2.85,0.6) {at most $-2Z^4/\mathcal B(q)<0$\\ {\hypersetup{linkcolor=provedG}(Proposition~\ref{prop:strict})}};
\draw[provedG,thin] (-2.85,0.8) -- (-1.64,0.09);
\end{tikzpicture}
\caption{The proof in the plane of complex energies $z$. If nothing scattered, the connected scattering
amplitude would vanish on an interval $I_0$ of physical energies just above $2m$. It would then vanish in the shaded half-disk, and
hence also at real $z$ just below $2m$. But there it is, up to a positive factor, the Euclidean four-point
function with its four poles removed, and we show that this is strictly negative.}
\label{fig:plane}
\end{figure}

\emph{A field that no longer creates the particle.} In momentum space, a
particle of mass $\lambda$ appears as a pole $1/(p^2+\lambda^2)$ of the
two-point function. Fix $M$ with $2m<M<3m$. By
Proposition~\ref{prop:oddspectrum}, the spin field has only finitely many
such poles with $\lambda\le M$. We remove those with $\lambda>m$ by a
polynomial in the Laplacian, and the pole at $m$ by the Klein--Gordon operator
$-\Delta+m^2$. The resulting field $j$ creates from the vacuum only states
of energy at least $M$. Since all even states other than the vacuum
have mass at least $2m$, the connected
four-point function of $j$ then decays so fast that we can integrate it against the product of the four exponentials $e^{q_i\cdot x_i}$ with
$|q_i|=m$, at every total energy $z$ between $0$ and $2m$
(Section~\ref{sec:productgap}).

\emph{A strict sign below the threshold.} Is anything left once the poles
are gone? This is the main step. The fourth cumulant of the spins is never positive,
and Huang's inequality bounds its absolute value from below. We integrate it against the exponential
weights \emph{before} the $q_i$ reach the mass shell $|q_i|=m$. As the $q_i$
approach the mass shell, our lower bound grows like the product of the four factors
$1/(m^2-|q_i|^2)$, and the four Klein--Gordon operators cancel exactly this
growth. In the limit we obtain
\[
 \mathcal L_q U_j\ \le\ -\frac{2Z^4}{\mathcal B(q)}\ <\ 0
 \qquad(0<z<2m),
\]
where $\mathcal L_qU_j$ is the integral of the fourth cumulant of $j$
against the weights, and $\mathcal B(q)$ is a finite sum of integrals of
the squared two-point function (Proposition~\ref{prop:strict}).

\emph{Across the threshold.} Above $2m$ two real particles can appear,
and the integral no longer converges. We separate out the part of
the spectral measure that causes this. The transform then continues to complex $z$
around $2m$, with a cut that starts at $2m$, and we can still vary both
relative momenta in a fixed complex neighborhood
(Proposition~\ref{prop:fixedisk}). We know the spectral
measure above $2m$ only as a whole. Since we do not know whether it has a density in
the total momentum $P$, we integrate over $P$ against a test function until we are back
below the threshold.

\emph{The collision.} On the upper side of the cut, the boundary value of
this function, tested with wave packets, is their connected scattering
amplitude up to a nonzero factor (Proposition~\ref{prop:lszphysical}). If nothing scattered, the boundary
value would vanish on an interval just above $2m$. A function that is
analytic in the upper half-disk and has boundary value zero on an interval
is zero everywhere, so our function would also vanish just below $2m$,
where we have shown that it is strictly negative.

In Section~\ref{sec:discussion} we compare our bound near the threshold with the
logarithmic law expected for interacting theories in two space dimensions,
and we list open problems. The appendices contain a
convergence argument for the lattice two-point function and the proof of
Lemma~\ref{lem:lszsource}.

\section{The odd spectrum below the three-particle threshold}
\label{sec:oddthreshold}
We use the zero-field thermal regime and the normalization of
\cite[Secs.~2--5]{Goel211}. Let $m>0$ be the mass gap and $R^{-1}$
the mesh. Spin reversal preserves the law, acts by a unitary involution
on the reflection space and commutes with the reconstructed Poincar\'e
representation. Indeed, on ordered tests it multiplies the degree-$j$
component by $(-1)^j$, and the same grading preserves the continued
Wightman functions. We use ``even'' and ``odd'' for its two eigenspaces.

\begin{proposition}\label{prop:oddspectrum}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The even subspace orthogonal to the vacuum has invariant mass at
least $2m$.
\item For each $b<3m$ the odd sector up to invariant mass $b$ consists
of finitely many isolated mass shells of finite multiplicity, with
isolation understood within that sector.
\end{enumerate}
\end{proposition}

Part (a) has a long history. Spencer \cite{Spencer} used correlation
inequalities to exclude even bound states below $2m$ in the
$\lambda(\varphi^4)_2$ model. On the lattice, the corresponding statement
is the decay rate of Ott and Velenik \cite{OV} which we described in
Section~\ref{sec:setup}. We need the bound uniformly on wide spatial tori
while the mesh tends to zero, so
we derive it again in that form. Part (b) needs one more ingredient,
a trace that contains the spin flip.

To prove part (a), we bound the correlation of two even products of spins by
sums of products of two odd correlations. Each factor decays at the rate
$m$, so the product decays at the rate $2m$.

For part (b), we insert the spin flip into the trace to separate the odd
states from the even ones, and we count the odd states of energy at most
$y<3m$ in a periodic box of side $w$. Up to an exponentially small error, the
trace on a box of side $2w$ behaves like that on four independent boxes of
side $w$. An odd state of the larger box then corresponds to a choice of
states in the four smaller ones with odd total parity. Below $3m$ only one
of the four can be excited, because two excited boxes with odd total parity
already cost $3m$. When we double $w$, the count therefore increases by a
factor of at most about four, so it grows at most like the area $w^2$. Each
odd mass shell, however, contributes at least a constant times $w^2$ states,
since we can place a wave packet at about $w^2$ separate places. Hence only
finitely many odd shells lie below $y$.

Sections~\ref{sec:cylinder} to~\ref{sec:count} are the proof of
Proposition~\ref{prop:oddspectrum}. A reader who accepts the proposition can
go on with Corollary~\ref{cor:thresholds}.

\subsection{The finite cylinder}\label{sec:cylinder}

Use the positive transfer matrix $T$ of \cite[Sec.~4]{Goel211} for the
two periodic spatial directions of lengths $u,v$. Write $\varrho$ for its Perron eigenvalue
(this is $\lambda$ in \cite{Goel211}), $H_{u,v}=-R\log(T/\varrho)$ and $F$
for the spin flip on a row. The Perron vector is even by positivity
and simplicity. For $\epsilon=0,1$ set
\[
 R^\epsilon_{u,v}(t)=\operatorname{Tr}(F^\epsilon e^{-tH_{u,v}}),
 \qquad
 Z^\epsilon(u,v,t)=\varrho^{Rt}R^\epsilon_{u,v}(t).
\]
For integer physical lengths the latter is the partition function
with a sign reversal on the closing time bonds if $\epsilon=1$.
In particular both traces are positive. We use two periodic estimates
from \cite[Lemmas 4.3--4.4]{Goel211}. With $L=\lceil C_1\log w\rceil$
for a sufficiently large fixed $C_1$, uniformly for large $R,w$,
\begin{equation}\label{eq:shortclock}
 0\le R^0_{u,v}(t)-1\le e^{-ct}
 \quad(L\le u,v\le 2w,\ t\ge L).
\end{equation}
Also, given any $\gamma<m$ with $\gamma>0$, the nonvacuum spectrum
on the square of side $w$ lies in $[\gamma,\infty)$ for all sufficiently
large $R,w$.

We first double the latter lower bound for nonvacuum even states.
On a finite zero-field ferromagnet with couplings $\beta_e\ge0$ on its
edges, let $\sigma_A$ be a monomial on an even set $A$, and take
another even set $B$ disjoint from $A$.
Writing $G(i,j)=\langle\sigma_i\sigma_j\rangle$, we have
\begin{equation}\label{eq:evencross}
 0\le \operatorname{Cov}(\sigma_A,\sigma_B)
 \le \sum_{i\in A,\,j\in B}G(i,j)
       \langle\sigma_{A\setminus\{i\}}\sigma_{B\setminus\{j\}}\rangle .
\end{equation}
Bounds of this kind are standard for random currents \cite{Aizenman},
and we include the short proof. We expand two copies of the model in
edge multiplicities. A multigraph with $n_e$ copies of the edge $e$ has
weight $\prod_e\beta_e^{n_e}/n_e!$. When we label the copies of each
edge of the total multigraph, a split of this total between the two
copies of the model is therefore the choice of a subset of the labeled
edges, and all choices have the same weight. For a fixed total with odd
vertices $A\cup B$, splits with first source set $C$ exist exactly when
each component meets $C$ evenly. When they exist their number is
independent of $C$, by symmetric difference with a fixed edge set
realizing a change of sources. The covariance therefore counts the
totals with a component meeting $A$ oddly, weighted by the number of
splits with empty first source set. Such a component also meets $B$
oddly and allows a first source set $\{i,j\}$ crossing from $A$ to $B$.
This proves the bound after division by the squared partition function.

We pass to the infinite periodic cylinder by free exhaustion in time, that
is, as a limit of finite cylinders with free ends.
For sets in two rows separated by $k$ steps, both factors in each
summand are odd correlations bounded by $e^{-\gamma k/R}$ by the
spectral theorem. All even row functions are linear combinations of
even monomials. Applying the resulting decay to any nonconstant even
eigenfunction of the stationary row chain, the Markov chain of successive
rows in \cite[Sec.~4.1]{Goel211}, with $R,w$ fixed and
$k\to\infty$, proves the bound $2\gamma$. The constants from expanding
a row function need not be uniform.

For the continuum conclusion take any bounded continuous even cylinder
observable, that is, a function of finitely many smears, supported at
positive times. Its reflected correlation after
subtracting the mean is bounded by its reflected squared norm times
$e^{-2\gamma t}$ at an additional time separation $t$. This follows
first on the periodic lattice by conditioning on the reflection row
and then in the limit. For fixed $t$, we use
\cite[Lemma 4.2 and Theorem 2.1]{Goel211} on a sufficiently large
square, with the time translation rounded to mesh units. Here and in
Section~\ref{sec:productgap} we first take the upper limit as
$R\to\infty$ at fixed $w$ and then let $w$ tend to infinity. The error
in the comparison of bounded expectations tends to zero in this order,
and we do not need a limit in $R$ at fixed $w$. These vectors are dense
in the even subspace by projection. We let $\gamma\uparrow m$ and
use Lorentz covariance to obtain the invariant mass bound. This proves
part (a).

\subsection{Twisting one cycle}
The needed estimate is
\begin{equation}\label{eq:twistdouble}
 \left|R^\epsilon_{2w,2w}(t)-R^\epsilon_{w,w}(t)^4\right|
 \le C e^{-c' w}
 \qquad (L\le t\le w,\ t\text{ integral}).
\end{equation}
For $\epsilon=0$ this is \cite[Eq.~(4.3)]{Goel211}. The doubling of
traces behind it was used before with one spatial circle
in \cite{JK,Othree}. Only the twisted case $\epsilon=1$ is new, and we
give the argument for both cases together.

The spin flip needs some care. When we rotate and use a spatial direction as
time, the reversed bonds lie within a row. The transfer
matrix still has positive entries and is positive definite, being a
positive diagonal congruence of the unchanged inter-row matrix.
There is no need for a ferromagnetic comparison in this geometry.

Fix $v\in\{w,2w\}$ and $L\le t\le w$. We consider the row with spatial
periods $v,t$, once as it is and once with a reversed seam on the $t$
cycle. Let $\varrho$ and $\varrho'$ be the two Perron eigenvalues, in
this order, let $A(s)$ be the trace over the time $s$ with the seam,
divided by $(\varrho')^{Rs}$, and put $a=(\varrho'/\varrho)^R$.
Since both partition functions can be computed with $s$ as time,
we have
\[
 Z^1(s,v,t)=(\varrho')^{Rs}A(s),\qquad
 Z^0(s,v,t)=\varrho^{Rs}R^0_{v,t}(s).
\]
When we compute their ratio with $t$ as time instead, the Perron
eigenvalues of the row with periods $s,v$ cancel. For $s=L,2L$ we
therefore obtain
\[
  a^s A(s)=R^0_{v,t}(s)\frac{Z^1(s,v,t)}{Z^0(s,v,t)}
         =R^0_{v,t}(s)\frac{R^1_{s,v}(t)}{R^0_{s,v}(t)}
         =1+O(e^{-cL}).
\]
The last step uses \eqref{eq:shortclock} and
$|R^1-1|\le R^0-1$, which holds because the vacuum contributes one to
both traces. The normalized eigenvalues in $A(s)$ lie in $(0,1]$ and
the largest is one, so $1\le A(2L)\le A(L)$. Dividing the estimate for
$s=2L$ by the one for $s=L$ gives
\[
 a^L\ \ge\ a^L\,\frac{A(2L)}{A(L)}\ =\ 1+O(e^{-cL}),
\]
hence $0\le A(L)-1\le C e^{-cL}$. Raising the sum of nonvacuum
eigenvalues at $L$ to the power $s/L$ gives $A(s)-1\le e^{-c's}$ for
$s\ge L$ after decreasing $c'$.

Consequently
$\log Z^\epsilon(2w,v,t)-2\log Z^\epsilon(w,v,t)=O(e^{-c'w})$
by using the first direction as time. In the original direction,
with $\varrho_{u,v}$ for the Perron eigenvalue of the row with periods
$u,v$, this is
\[
 \log R^\epsilon_{2w,v}(t)-2\log R^\epsilon_{w,v}(t)
 + t R\log(\varrho_{2w,v}/\varrho_{w,v}^2).
\]
At $t=w$ the two trace logarithms are exponentially small by
\eqref{eq:shortclock}, so the linear term is exponentially small there
as well. For $t\le w$ it is smaller still. We apply the resulting estimate
in both spatial directions and obtain \eqref{eq:twistdouble} by spatial
symmetry and boundedness of the traces.

\subsection{Counting and spatial sampling}\label{sec:count}
Since the flip equals $-1$ exactly on the odd states, half the
difference of the two traces counts odd states with their heat weights,
\[
 \tfrac12\big(R^0_{w,w}(t)-R^1_{w,w}(t)\big)
   =\sum_{E\ {\rm odd}}e^{-tE}.
\]
On the fourth-power side we count ordered quadruples of
\emph{odd total parity} in the same way,
\[
 \tfrac12\big(R^0_{w,w}(t)^4-R^1_{w,w}(t)^4\big)
   =\sum_{(E_1,\ldots,E_4)\ {\rm odd}}e^{-t(E_1+E_2+E_3+E_4)} .
\]
An odd quadruple with more than one
nonvacuum entry costs at least $3\gamma$, since it contains either
three odd entries or an odd entry and a nonvacuum even entry.

Let $N^-_w(z)$ count odd energies up to $z$ on a square of side $w$.
Choose $b<y<y_1<3\gamma<3m$. Use the polynomial filter in the proof
of \cite[Theorem 4.1]{Goel211} with $D=\lfloor\sqrt w\rfloor$,
$h=D^{-1/8}$ and threshold $z\in[y,y_1]$. It is the binomial
upper tail at $\lceil D e^{-z-h/2}\rceil$ with success probability
$e^{-E}$. Its degrees lie between $L$ and $D$ and its coefficient
norm is at most $3^D$. Its value is in $[0,1]$, at least
$1-\epsilon_w$ for $E\le z$ and at most $\epsilon_w e^{-LE}$
for $E\ge z+h$, where $\epsilon_w=C e^{-cD^{3/4}}$.
These estimates use only a bounded positive interval of thresholds,
as is seen by reserving $L$ successes in the last binomial tail
and absorbing $D^L$ into the concentration bound.
For $y_1+h<3\gamma$, \eqref{eq:twistdouble} gives
\[
 (1-\epsilon_w)N^-_{2w}(z)
 \le 4N^-_w(z+h)+\epsilon_w R^0_{w,w}(L)^4+C3^D e^{-c'w}.
\]
Indeed, the filtered sum over the odd states at width $2w$ differs from
the filtered sum over odd quadruples at width $w$ by at most
$C3^De^{-c'w}$. An odd quadruple of total energy below $z+h$ has one odd and
three vacuum entries, which gives the first term. The other quadruples
contribute at most $\epsilon_w$ times half the difference of
$R^0_{w,w}(L)^4$ and $R^1_{w,w}(L)^4$, and this is at most the second
term.
We iterate with $1+N^-$ in place of $N^-$ to absorb the additive
error. Both shifts and relative errors are summable on dyadic
widths. We start the iteration above a fixed dyadic width $w_0$ at
which the sum of shifts is less than $y_1-y$. The initial bound
$N^-_{w_0}(y_1)\le e^{L(w_0)y_1}R^0_{w_0,w_0}(L(w_0))$
is uniform in $R$. This yields $N^-_w(y)\le C_y w^2$ for all
sufficiently large dyadic $w$, uniformly in all sufficiently large $R$.

We now turn the count into a statement about the mass spectrum. For this we
carry out the spatial sampling argument of
\cite[Lemma 5.2 and Proposition 5.3]{Goel211} within the odd subspace.
Since this subspace is Lorentz invariant, the spectral measure argument
there applies on any compact positive mass interval. Suppose that the odd
spectrum through $b$ had infinitely many mass degrees of freedom, that is,
infinitely many shells, a shell of infinite multiplicity or a
continuous part. Then there would be arbitrarily many
orthogonal packets of energy below $y_0\in(b,y)$ with all their
translates on one fixed spatial lattice orthonormal. We approximate each
packet by a bounded Lipschitz cylinder and project it to its odd part. The
periodic row vectors then remain odd since conditioning commutes with spin
reversal. The Gram matrices and the translated heat matrices of these
vectors are compared with those in the bulk as in
\cite[Proposition 5.3]{Goel211}, now with the odd projection through $y$ as
the projection in finite volume.
Thus $n$ such packets force at least
$c n w^2$ odd states for large dyadic $w$ and then large $R$. Here
$c>0$ depends on $b,y_0,y$ and on the square of momenta used in
\cite[Lemma 5.2]{Goel211}, but not on $n$. The count just proved
bounds $n$. This proves part (b) and hence
Proposition~\ref{prop:oddspectrum}.

\begin{corollary}\label{cor:thresholds}
In the even sector orthogonal to the vacuum the spectrum of the
invariant mass is $[2m,\infty)$. In the odd sector it is discrete below
$3m$ and contains $[3m,\infty)$. The scattering states of two,
respectively three, spin particles have absolutely continuous mass
spectrum on these half-lines, and it charges every open subinterval.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:oddspectrum} it remains to show that both
half-lines are filled. The spin interpolates a
nonzero odd scalar particle of mass $m$ by \cite[Sec.~5.3]{Goel211}.
The scattering isometries in \cite[Proposition 5.4]{Goel211} preserve
spin parity by their construction on products of interpolating fields.
Two and three copies of this particle therefore supply even and odd
continua, respectively. Indeed, on the product of $n$ mass shells
the total invariant mass ranges from $nm$ to infinity by taking two
opposite momenta and the others zero. Its gradient can vanish only
when all velocities coincide, a null set for $n=2,3$. Hence the
pushforward of the momentum measure is absolutely continuous above
threshold and charges every open subinterval there.
\end{proof}

\section{A Euclidean source and its four-point decay}
\label{sec:productgap}
Write $\phi$ for the Euclidean spin field. Fix $2m<M<3m$.
A spin particle of mass $\lambda$ appears in the Fourier transform of the
two-point function as a term proportional to $1/(p\cdot p+\lambda^2)$, so we
can remove it by multiplying by $r+\lambda^2$, where $r$ stands for
$p\cdot p$. We use this to
build a field $j$ which creates from the vacuum only states of energy at
least $M$, while its four-point function still contains the scattering
of the lightest particle.
Let $\mathcal D$ be the finite set of distinct odd masses in $(m,M]$
from Proposition~\ref{prop:oddspectrum}, and put
\[
 Q(r)=\prod_{\lambda\in\mathcal D}
      \frac{r+\lambda^2}{\lambda^2-m^2},\qquad
 \psi=b*Q(-\Delta)\phi,\qquad j=(-\Delta+m^2)\psi .
\]
If $\mathcal D$ is empty, then $Q=1$. The polynomial $Q$ removes the
heavier spin particles with masses up to $M$, the convolution with $b$
makes the field smooth, and the Klein--Gordon operator removes the
lightest particle.
Here $\Delta$ is the Euclidean Laplacian and $b$ is nonnegative,
smooth, radial and supported in the unit ball. Normalize
$\widehat b(i m e)=1$ for any real unit vector $e$, using
$\widehat b(p)=\int e^{-ip\cdot x}b(x)\,dx$.
The same value holds on the whole complex quadric $p\cdot p=-m^2$:
the homogeneous Taylor coefficients are rotation-invariant on real
arguments and hence polynomials in $p\cdot p$ also over the complex
numbers. In particular $Q(-m^2)=1$ and the two filters in $\psi$
preserve the spin's mass-$m$ residue.

For a centered field $a$ denote its joint fourth cumulant by $U_a$,
with the ordinary sign (fourth moment minus the three pairings).
All derivatives of $\psi,j$ are smears of $\phi$ with translated
compact smooth tests. Their fixed moments are bounded uniformly in
the centers by \cite[Eq.~(5.1)]{Goel211}. Multilinearity gives
\begin{equation}\label{eq:amputatej}
 U_j=\prod_{i=1}^4(-\Delta_i+m^2)U_\psi,\qquad
 U_\psi=b^{\otimes 4}*
        \left(\prod_{i=1}^4 Q(-\Delta_i)\right)U_\phi .
\end{equation}
The second identity is distributional and the first is smooth,
including across equal times.

For any time axis, a single $j$ supported strictly in the positive
half-space defines a reflection vector with spectral support in
$H\ge M$. In fact, in the single-field spectral representation
\cite[Sec.~5.3]{Goel211}, evaluating the test at time decay rate
$\omega_\lambda(p)=\sqrt{\lambda^2+|p|^2}$ and spatial momentum $p$
multiplies its transform by $(m^2-\lambda^2)Q(-\lambda^2)$.
This follows by integration by parts within the open half-space.
All remaining masses are above $M$. The same assertion holds for
derivatives of $j$. In particular its covariance is bounded by
$C e^{-M|x-x'|}$, using the line of centers as time and absorbing
the widths of the two supports in $C$.

The next lemma says how fast the four-point function of $j$ decays.
When we read an axis as time, the state between the first and the second
point is created by one $j$ and costs $M$ per unit length. Between the
second and the third point the state is even, so it costs $2m$ by
Proposition~\ref{prop:oddspectrum}(a). Between the third and the fourth
point it is again created by one $j$ and costs $M$
(Figure~\ref{fig:gaps}).

\begin{lemma}\label{lem:productgap}
Let $d$ be the diameter of four centers. Project them onto any
oriented unit axis and let $g_1,g_2,g_3$ be the successive gaps in
increasing order. Then
\[
 |U_j(x_1,x_2,x_3,x_4)|
 \le C(1+d)^2\exp\{-M(g_1+g_3)-2m g_2\}.
\]
The same estimate holds, with a new constant, after any fixed number
of derivatives in the centers. In particular one may use the bound
$C(1+d)^2 e^{-2md}$ by projecting onto a diameter.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.6mm]}]
\fill[accBfill] (0,0) rectangle (2.8,0.62); \fill[accAfill] (2.8,0) rectangle (7.0,0.62); \fill[accBfill] (7.0,0) rectangle (9.8,0.62);
\node at (1.4,0.31) {odd, $\ge M$}; \node at (4.9,0.31) {even, $\ge 2m$}; \node at (8.4,0.31) {odd, $\ge M$};
\node[above] at (1.4,0.66) {$e^{-Mg_1}$}; \node[above] at (4.9,0.66) {$e^{-2mg_2}$}; \node[above] at (8.4,0.66) {$e^{-Mg_3}$};
\draw[inkD,->] (-1.0,0) -- (11.0,0) node[right,inner sep=2pt] {axis};
\foreach \xx in {0,2.8,7.0,9.8}{\draw[inkD,thin] (\xx,0) -- (\xx,0.62); \fill[inkD] (\xx,0) circle (0.1); \node[below,inner sep=5pt] at (\xx,0) {$j$};}
\foreach \aa/\bb/\lab in {0/2.8/g_1,2.8/7.0/g_2,7.0/9.8/g_3}{\draw[inkM,<->] (\aa+0.25,-0.28) -- (\bb-0.25,-0.28) node[midway,below,inner sep=3pt] {$\lab$};}
\end{tikzpicture}
\caption{The rates in Lemma~\ref{lem:productgap}. The product of the two pair expectations is subtracted, so the even
state in the middle is orthogonal to the vacuum.}
\label{fig:gaps}
\end{figure}

\begin{proof}
We rotate before taking lattice approximations, so that the chosen axis is
time. Relabel in increasing order and write $a_i$ for the four
smears, allowing derivatives. The constants are uniform in the
rotation because the rotated tests have uniformly bounded seminorms.
We cut at each gap that exceeds four. If the middle gap has a cut,
first consider
\[
 \mathbb E[a_1a_2a_3a_4]
       -\mathbb E[a_1a_2]\mathbb E[a_3a_4].
\]
Otherwise consider just the fourth moment. The two crossing
pairings cost at least $M(g_1+2g_2+g_3)$ in the exponent.
When $g_2\le4$ the remaining pairing costs $M(g_1+g_3)$,
which suffices.

We group consecutive insertions between the cuts into slabs, extending
the outermost centers of each slab by two on both sides. The unused
gap at a cut is $g_i-4$. If there is no cut, the moment bound
suffices. Otherwise the first and last slabs are endpoint vectors.
We clip each variable in the strictly interior slabs by the odd map
$r\mapsto\max(-\Lambda,\min(\Lambda,r))$ for $\Lambda=1+d$. We use real
smears. The resulting error in either expression is at most
$C e^{-c\Lambda^2}$ by H\"older and the $C\sqrt q$ bound for the $L^q$
norms from \cite[Eq.~(5.1)]{Goel211}. This is smaller than the claimed
bound up to a constant. A slab between the endpoints costs at most
$\Lambda$ per insertion. We explain why all unused gaps can be
estimated simultaneously.

On the periodic spatial cylinder of the preceding section use
the stationary row chain. A slab carrying a bounded functional $f$
has bilinear form
$\mathbb E[\overline{u(\varsigma_-)} f v(\varsigma_+)]$, where
$\varsigma_-,\varsigma_+$ are the spins on its two boundary rows.
Its norm is at most $\|f\|_\infty$ by Cauchy--Schwarz and stationarity.
Endpoint vectors are conditional means on their inner rows. The
Markov property composes these forms with the row transition powers
in the unused gaps, rounding slab boundaries to lattice rows.
At the middle cut subtracting the displayed product inserts the
projection off constants. Both sides there are even, also after
clipping. Thus this gap gives $e^{-2\gamma(g_2-4)}$ in the limit
by \eqref{eq:evencross} and the even cylinder estimate, for every
$0<\gamma<m$. At each outer cut keep the \emph{norm} of the adjacent
singleton endpoint vector propagated through the whole unused gap.
These two norms, when both occur, use different gaps. An endpoint
without an outer cut only requires its unpropagated norm.

When all three gaps are cut, we can write the result in one line. Let
$v_1,v_4$ be the endpoint vectors of $a_1,a_4$, let
$a_2^\Lambda,a_3^\Lambda$ be the clipped variables, and let
$\mathsf T_g$ be the row transition over the length $g$. Up to a factor
which tends to one and comes from rounding the gaps to lattice rows,
we have
\begin{multline*}
 \big|\mathbb E[a_1a_2^\Lambda a_3^\Lambda a_4]
      -\mathbb E[a_1a_2^\Lambda]\,\mathbb E[a_3^\Lambda a_4]\big|\\
 \le \|\mathsf T_{g_1-4}v_1\|\;\Lambda\;e^{-2\gamma(g_2-4)}\;
     \Lambda\;\|\mathsf T_{g_3-4}v_4\| .
\end{multline*}
If an outer gap is not cut, the endpoint slab contains more than one
insertion and we use its unpropagated norm. If the middle gap is not
cut, we estimate the fourth moment alone and the factor
$e^{-2\gamma(g_2-4)}$ is absent.

To pass to the limit we temporarily clip the endpoint variables too, at a
separate fixed height. The squared
norm of any endpoint vector after propagation by $l$ rows equals
the correlation of its slab with its reflection separated by $2l$
additional rows, by reversibility. This also covers $l=0$.
All expectations in the inequalities now involve fixed bounded
continuous functions of finitely many smears. We take the upper limit as the mesh tends to zero on sufficiently wide cylinders and then let the
width tend to infinity,
using \cite[Lemma 4.2 and Theorem 2.1]{Goel211} as for the even
gap. Mesh rounding changes the shifted tests by a vanishing amount
in the bulk second moment. We then remove the endpoint clips in ordinary
$L^q$ for each finite $q$, so that the endpoint norms become the continuum
reflection norms. They are bounded by the ordinary moment estimates.
The propagated singleton norms gain an additional
$e^{-M(g_i-4)}$ by the single-field calculation. We need the continuum
limit first, because the filter $Q$ is adapted to the masses of the
limiting theory and not to the spectrum on the lattice. There are at most
two interior insertions. Taking $\gamma\uparrow m$ and absorbing
all bounded gap losses proves the assertion.
\end{proof}

For later use fix the coordinates, with $X,y,y'\in\mathbb R^2$,
\begin{equation}\label{eq:paircoords}
\begin{aligned}
 x_1&=(-T/2-s/2,-X/2+y/2), & x_2&=(-T/2+s/2,-X/2-y/2),\\
 x_3&=( T/2+s'/2,X/2+y'/2), & x_4&=( T/2-s'/2,X/2-y'/2).
\end{aligned}
\end{equation}
The transform $J(z,P;s,k;s',k')$ integrates $U_j$ in $T,X,y,y'$
against
\[
 \exp\{zT-iP\cdot X+ik\cdot y-ik'\cdot y'\}.
\]
Fourier transforms here have no prefactor in the forward direction.
For real momenta the integral, also integrated over $s,s'$, converges
absolutely for $|\operatorname{Re}z|<2m$ by Lemma~\ref{lem:productgap}.
We also need it at imaginary relative momenta. There the
weight grows as fast as $e^{2md}$ in some directions, and we use that
$U_j$ decays faster in exactly these directions.

\begin{lemma}\label{lem:margin}
Let $0<z_0<2m$, let $e$ be a spatial unit vector, and put
$\kappa_0=(m^2-z_0^2/4)^{1/2}$. The integral of $U_j$ over
$T,X,y,y',s,s'$ against
\[
 \exp\{zT-iP\cdot X+ik\cdot y-ik'\cdot y'+\delta s+\delta's'\}
\]
converges absolutely and uniformly for all complex
$(z,P,k,k',\delta,\delta')$ in a neighborhood of
$(z_0,0,i\kappa_0e,i\kappa_0e,0,0)$.
\end{lemma}
\begin{proof}
At the center of the neighborhood the weight is
$\exp\{z_0T-\kappa_0e\cdot y+\kappa_0e\cdot y'\}
=\exp\{\sum_i q_i\cdot x_i\}$ with the four real vectors
\[
 q_1=(-z_0/2,-\kappa_0e),\qquad q_2=(-z_0/2,\kappa_0e),\qquad
 q_3=-q_1,\qquad q_4=-q_2 .
\]
They have length $m$, are opposite in the pairs $(1,3),(2,4)$, and
$q_1,q_2$ are not parallel because $z_0$ and $\kappa_0$ are positive.
Their total pairing with the centers is
$q_1\cdot(x_1-x_3)+q_2\cdot(x_2-x_4)$, which is at most $2md$. On the
diameter axis we have $g_1+g_2+g_3=d$, so the decay exponent in
Lemma~\ref{lem:productgap} is $2md+(M-2m)(g_1+g_3)$. If $g_1=g_3=0$ and
$d>0$, the centers are two coincident pairs at distance $d$, since no
distance can exceed $d$. Equality in the weight bound would then require
both opposite pairs to be parallel to this axis, which is impossible.

At unit diameter the decay exponent, maximized over the continuous
family of axes, therefore exceeds the exponent of the weight for every
configuration. By compactness modulo translations the difference is at
least some $\theta>0$, and by scaling it is at least $\theta d$ in
general. When we move the six parameters by a sufficiently small
amount, the modulus of the weight changes by a factor of at most
$e^{\theta d/2}$. The integrand is then bounded by
$C(1+d)^2e^{-\theta d/2}$, which is integrable over the differences of
the centers.
\end{proof}

\section{A strict bound after removing all four poles}\label{sec:bound}

We work first with the original spin field. Write $G$ for its
two-point kernel and $D=-U_\phi/2$. The bound comes from an inequality of
Huang for the lattice model, which we recall first. On a finite zero-field
ferromagnet or in its free limit, let $G$ and $D$ denote the same
quantities for the spins. For four sites $x_1,\ldots,x_4$ we put
\[
 H^x_{ij}(u,v)=G(x_i,u)G(x_j,v)+G(x_i,v)G(x_j,u).
\]
Let $\mathcal P$ be a set of two different pairings $ij|kl$ of the four
labels, and let $w\ge0$ have finite support. Then
\cite[Proposition 2.2, Eq.~(2.13)]{Huang} states that
\[
 \Big(\sum_u w(u)\prod_{i=1}^4G(x_i,u)\Big)^2
 \le D(x_1,x_2,x_3,x_4)\sum_{ij|kl\in\mathcal P}\sum_{u,v}
     w(u)w(v)G(u,v)^2H^x_{ij}(u,v)H^x_{kl}(u,v).
\]
We use the numbering of the second version of \cite{Huang}, which
differs from that of the first. The idea is a second-moment argument with
random currents. The left side contains the mean, and the last factor
bounds the second moment, of the weighted number of sites that two
independent random clusters have in common, one through $x_i,x_j$ and one
through $x_k,x_l$. The quantity $D$ measures how often all four points lie
in one cluster. When we integrate over the external
points against exponential weights, the left side contains eight factors of
the two-point function at the external momenta, and the last factor contains
four. Four of them are left for $D$, and these are the four poles that we
need.

For a pairing $\mathfrak p=ij|kl$ let $\mathcal S\pitchfork\mathfrak p$
mean that $\mathcal S$ selects one label from each pair. For $12|34$ the
four choices are $\{1,3\},\{1,4\},\{2,3\},\{2,4\}$. For
$q=(q_1,\ldots,q_4)$ in $(\R^3)^4$ with $\sum q_i=0$ define
\[
 L(a)=\int_{\R^3} e^{a\cdot x}G(x)\,dx,\quad
 B(a)=\int_{\R^3} e^{a\cdot x}G(x)^2\,dx,\quad
 \mathcal B(q)=\sum_{\mathfrak p\in\mathcal P}\
 \sum_{\mathcal S\pitchfork\mathfrak p}
 B\Big(\sum_{i\in \mathcal S}q_i\Big).
\]
The first two integrals are finite for $|a|<m$ and $|a|<2m$,
respectively. Indeed $G$ is locally square integrable as detailed
below, and \cite[Theorem 1.1]{Goel211} gives
\begin{equation}\label{eq:yukawapole}
 G(x)=\frac{Z e^{-m|x|}}{4\pi |x|}
          +O(e^{-(m+\epsilon)|x|}/|x|),\qquad
 L(a)=\frac{Z}{m^2-|a|^2}+O(1)
\end{equation}
at infinity and as $|a|\uparrow m$, respectively, with $Z>0$.
The second formula follows by integrating the first term in polar
coordinates and using the integrable error with weight $e^{m|x|}$.

For a translation-invariant kernel $F$ on four points use the notation
$\mathcal L_q F$ for the integral with weight $\exp(\sum_i q_i\cdot x_i)$
per unit translation volume. Equivalently set $x_4=0$ and integrate
the three differences. For densities defined almost everywhere this
means the integral of the density on the difference space. The
coordinates in \eqref{eq:paircoords}, together with the mean of the
four points, have absolute Jacobian one.

\begin{lemma}\label{lem:fourrows}
Suppose $q_1=-q_3$, $q_2=-q_4$ and $\max_i |q_i|<m$. Then
\begin{equation}\label{eq:integratedfour}
 0<\frac{\prod_i L(q_i)}{\mathcal B(q)}
 \le \mathcal L_q D < \infty .
\end{equation}
\end{lemma}
\begin{proof}
We explain the passage from spin variables to continuum kernels,
since a contact contribution to the squared pair could affect this
estimate. Give each mesh site volume $R^{-3}$ and put
$G_R(u)=(R^3/S)^2 G_\beta(Ru)$ on mesh displacements, with the
normalization of Section~\ref{sec:setup}. By the scale bounds in
\cite[Sec.~2.1]{Goel211} and ferromagnetic monotonicity,
\[
 0\le G_R(u)\le C (|u|+R^{-1})^{-p_+}\quad (|u|\le 1),
 \qquad p_+<3/2 .
\]
On compact sets away from zero the kernels are uniformly bounded.

By Lemma~\ref{lem:paircvg} in Appendix~\ref{app:pair}, the piecewise
constant interpolations of $G_R$ converge to $G$ strongly in
$L^2_{\rm loc}(\R^3)$. In particular $G_R^2$ converges to $G^2$ in
$L^1_{\rm loc}$, so that no contact contribution appears in the squared
pair. The same convergence holds for the two-variable kernels on compact
sets.

By the two-current identity \cite[Eq.~(2.5)]{Huang} and convergence
of the spin moments we have for each pairing
\begin{equation}\label{eq:pairmajorant}
 0\le D(x_1,x_2,x_3,x_4)\le G(x_i-x_j)G(x_k-x_l).
\end{equation}
The lower bound is Lebowitz's inequality \cite{Lebowitz}, and both
bounds follow from Aizenman's random current analysis \cite{Aizenman}.
In particular the limiting measure has a density. To see finiteness
in \eqref{eq:integratedfour}, take the geometric mean of the
$13|24$ and $12|34$ bounds with weights $1-\eta,\eta$, where
$0<\eta<1-\max_i|q_i|/m$. The weight in the integral costs
at most $\max_i |q_i| (|x_1-x_3|+|x_2-x_4|)$. The four edges
connect all the points, so a strictly positive exponential margin
remains in the diameter. The local singularities are integrable
uniformly on unit cubes of the three differences by H\"older applied
to the two disjoint-pair products, each locally integrable uniformly
in translations. This also proves convergence in an open neighborhood
of the indicated weights.

Take compactly supported nonnegative continuous $f_i,w$, and set
$F_i=G*f_i$, $H_{ij}(u,v)=F_i(u)F_j(v)+F_i(v)F_j(u)$.
The inequality of Huang recalled above implies
\begin{align}
 \left(\int w(u)\prod_i F_i(u)\,du\right)^2
 &\le D(f_1,f_2,f_3,f_4)\nonumber\\
 &\quad{}\times\sum_{ij|kl\in\mathcal P}\iint w(u)w(v)G(u-v)^2
                 H_{ij}(u,v)H_{kl}(u,v)\,du\,dv .
 \label{eq:weightedrows}
\end{align}
Indeed, on the lattice take square roots in that inequality, sum
over the four external points with the product weight, and apply
Cauchy--Schwarz before squaring again. Each external point occurs
once in each term of the second factor, giving exactly the convolutions.
Rescaling each spin by $R^3/S$ preserves the inequality by homogeneity.
We use site volumes in every sum. The convolutions converge uniformly on
compact sets by the pair convergence and uniform continuity of the
tests. The squared pair converges in local $L^1$ by Lemma~\ref{lem:paircvg}.
This gives \eqref{eq:weightedrows}, including for bounded tests
cut off on cubes by approximation using \eqref{eq:pairmajorant}.

Take $C_N=[-N,N]^3$, $w=\mathbf 1_{C_N}$ and
$f_i(x)=\mathbf 1_{C_N}(x)e^{q_i\cdot x}$. Each $F_i(u)$ is at most
$e^{q_i\cdot u} L(q_i)$. On $C_{N-r}$ it is at least this expression
with $L$ integrated only over $C_r$. Therefore the unsquared integral
on the left divided by $|C_N|$ tends to $\prod_i L(q_i)$, taking
$N\to\infty$ then $r\to\infty$. The first factor on the right is
at most $|C_N|\mathcal L_q D$ by fixing $x_4$ and extending the
other integrals. In the second factor each choice of $\mathcal S$ gives
the exponential of $(u-v)\cdot\sum_{i\in \mathcal S}q_i$, since
$q_1+q_2+q_3+q_4=0$. It is thus bounded
in total by $|C_N|\mathcal B(q)\prod_i L(q_i)$. We cancel the volumes and one positive product, and this proves the lemma.
\end{proof}

At $q=0$ the lemma is Huang's one-bubble inequality
\cite[Theorem 1.1]{Bubble} in the form for two pairings, since then
$\mathcal B(0)=8B(0)$ and \eqref{eq:integratedfour} reads
$-\mathcal L_0U_\phi\ge L(0)^4/(4B(0))$. As noted there, such a bound had been
proposed by Fern\'andez, Fr\"ohlich and Sokal \cite[Sec.~14.1.6]{FFS}. Huang uses all
three pairings and has the better constant $(3-\sqrt3)/4$ in place of
$1/4$. What we add are the exponential weights, which let us approach the
four poles, and the passage to the continuum limit.

\begin{proposition}\label{prop:strict}
For $0<z<2m$, a spatial unit vector $e$, and
$\kappa=(m^2-z^2/4)^{1/2}$, set
\[
 q_1=(-z/2,-\kappa e),\qquad q_2=(-z/2,\kappa e),
 \qquad q_3=-q_1,\qquad q_4=-q_2.
\]
Then
\begin{equation}\label{eq:strict}
 \int_{\R^2} J(z,0;s,i\kappa e;s',i\kappa e)\,ds\,ds'
 =\mathcal L_q U_j\ \le -\frac{2 Z^4}{\mathcal B(q)}<0 .
\end{equation}
\end{proposition}
\begin{proof}
Each $|q_i|=m$ and every two-vector sum has length less than
$2m$. Hence $\mathcal B(q)$ is finite and positive. For $0<r<1$
the identity \eqref{eq:amputatej} gives
\[
 -\tfrac12\mathcal L_{rq} U_j
 =\mathcal L_{rq} D\ \prod_{i=1}^4
 \big[(m^2-r^2m^2) Q(-r^2m^2)\widehat b(i r q_i)\big].
\]
This is convolution with compact smooth differentiated bumps on
the difference space. The absolute convergence established in
Lemma~\ref{lem:fourrows} justifies the identity without a boundary
term. Near $r=1$ all factors are positive. Apply
\eqref{eq:integratedfour} and let $r\uparrow1$.
Equation \eqref{eq:yukawapole} cancels each vanishing factor, and
the other multipliers tend to one. On the left we use
Lemma~\ref{lem:margin}. This proves \eqref{eq:strict}.
\end{proof}

For the pairings $12|34$ and $14|23$ the vectors
$\sum_{i\in\mathcal S}q_i$ have length $0$, $z$ or $2\kappa$. Since $B$
depends only on the length of its argument, we may write
\[
 \mathcal B(q)=4B(0)+2B(2\kappa)+2B(z)
\]
in this case, with $B$ taken at a vector of the indicated length.

\section{A fixed neighborhood in relative momenta}
\label{sec:fixedisk}

Here and below we carry total spatial momentum $P$ as a measure
variable on a compact ball $\mathcal N\subset\mathbb R^2$. A continuous
function of $P$ represents its density against $d^2P$. We denote
the total variation norm by $\|\cdot\|_{\rm TV}$. Above $2m$ we never
evaluate the spectral measure at a single value of $P$, since it might
have no density there. In particular
no assertion about an individual spectral fiber is needed.

For weakly coupled $P(\varphi)_2$ models, the structure near the
two-particle threshold is
known from the Bethe--Salpeter equation \cite{DE,SZ}. Here we have no
small coupling, and we obtain the decomposition from the decay in
Lemma~\ref{lem:productgap}.

In Figure~\ref{fig:plane} we are now at the point $2m$. To the left of it,
the integral over the time $T$ between the two pairs converges. To the right of
it this fails, because the pairs can be connected by states with energies
$E$ just above $2m$, and these decay only like $e^{-ET}$. We take out
the part of the spectral measure with energies between $2m$ and some
$E_*<M$ by hand. Its integral over $T$ is explicit, and it is the cut in the
figure. What is left decays faster than $e^{-2mT}$, so its transform
continues through the threshold. The next proposition says this, and it says
it for all relative momenta in a fixed complex neighborhood.

\begin{proposition}\label{prop:fixedisk}
Fix $2m<E_*<M$. For some $r>0$, on $|z-2m|<r$ and
$|\operatorname{Im} k|,|\operatorname{Im} k'|<r$, the continuation
of the transform in \eqref{eq:paircoords} from real momenta and
$\operatorname{Re}z<2m$ has the form, off the cut,
\begin{equation}\label{eq:Jcauchy}
 J(z,dP;s,k;s',k')=
 \mathcal R(z,dP;s,k;s',k')+
 \int_{[2m,E_*]}\frac{d\nu(E,P;s,k;s',k')}{E-z}.
\end{equation}
Here $\mathcal R$ is holomorphic through the cut, jointly in $z\in\C$
and $k,k'\in\C^2$, with values in measures on $\mathcal N$. The measure
$\nu$ on
$[2m,E_*]\times \mathcal N$ is holomorphic in $k,k'$. Uniformly in a smaller
neighborhood, for constants $C,c>0$,
\[
 \|\mathcal R\|_{\rm TV}+\|\nu\|_{\rm TV}
       \le C e^{-c(|s|+|s'|)} .
\]
\end{proposition}

\begin{proof}
Let $V_a(s,y)$ be the positive-time reflection vector for the product
of two $j$ insertions centered at $(a+s/2,y/2)$ and $(a-s/2,-y/2)$,
with its vacuum component removed. Use $a\ge |s|/2+2$. The vector
is even and uniformly bounded by the ordinary fourth moment.
Writing $\Pi=\mathbf 1_{[2m,E_*]}(H)$, put
\[
 V_{\rm low}(s,y)=e^{aH}\Pi V_a(s,y).
\]
The operator with the cutoff is bounded for each $a$. Since
$V_{a+t}(s,y)=e^{-tH}V_a(s,y)$ for $t\ge0$, the result is independent
of $a$. We claim that
\begin{equation}\label{eq:pairsmall}
 \|V_{\rm low}(s,y)\|\le C e^{-c(|s|+|y|)} .
\end{equation}
In the reflected squared norm of $V_a$, the within-pair product
cancels. The remaining two products of covariances cost at least
$4Ma$ in the exponent, since the two temporal distances across the
reflection plane sum to $4a$. The connected term costs at least
$2M|s|+2m(2a-|s|)$ along time by Lemma~\ref{lem:productgap},
and at least $2m|y|$ along the spatial difference.
The polynomial prefactor is bounded by $C(1+a+|y|)^2$. Together we have
\[
 \|V_a(s,y)\|^2\le C(1+a+|y|)^2
   \min\big\{e^{-2M|s|-2m(2a-|s|)},\,e^{-2m|y|}\big\}+C e^{-4Ma},
\]
and $\|V_{\rm low}(s,y)\|^2$ is at most $e^{2E_*a}$ times the left side.

If $|y|\le C_0(1+|s|)$ use $a=|s|/2+2$. Then $2E_*a=E_*|s|+4E_*$, while
both terms on the right decay at least as fast as $e^{-2M|s|}$ up to the
polynomial. This leaves a gain
$(2M-E_*)|s|$ up to bounded losses. Otherwise use $a=\eta|y|$,
where $0<\eta<m/E_*$ and $C_0$ is large enough to ensure admissibility.
The spatial estimate leaves a gain $(2m-2E_*\eta)|y|$, and the
covariance products still decay exponentially, since $2M>E_*$. This proves
\eqref{eq:pairsmall}.

Let $\Sigma=|s|+|s'|$, $Y=|y|+|y'|$, and denote the Fourier transform
in $X$ alone of the cumulant in \eqref{eq:paircoords} by $C_T$,
suppressing the relative coordinates. For $T\ge0$ subtract from
$C_T$ the Fourier transform in $X$ of
\begin{equation}\label{eq:lowtime}
 \langle V_{\rm low}(s,y),e^{-TH}U(0,X)V_{\rm low}(s',y')\rangle ,
\end{equation}
where $U(0,X)$ translates the second pair by $X$. In the adopted
Fourier convention let $\mu$ be the joint spectral measure between
these vectors, with the spatial sign taken so that the kernel is
$e^{iP\cdot X}$, multiplied by $(2\pi)^2$. If the translation acts by
$e^{-ip\cdot X}$ on momentum $p$, this means $P=-p$. Thus the subtracted
measure is $\int e^{-TE}\,d\mu(E,P)$, and
$\|\mu\|_{\rm TV}\le C e^{-c(\Sigma+Y)}$ by orthogonality of the joint
projections and \eqref{eq:pairsmall}. For $T<0$ subtract nothing.
Write $D_T$ for the result, including when the slabs overlap.

We show, for some $\epsilon>0$,
\begin{equation}\label{eq:remaindertv}
 \|D_T\|_{\rm TV}\le C e^{-(2m+\epsilon)T-\epsilon(\Sigma+Y)}
       \quad(T\ge0).
\end{equation}
First, the diameter is at least $|T|+\Sigma/2$ by considering the
outer endpoints of the two temporal intervals. It is also at least
$\max(|X|,Y/2)$ by convexity and the within-pair distances.
Therefore, for any small $\rho>0$,
\[
 \|C_T\|_{\rm TV}
 \le |\mathcal N|\int_{\mathbb R^2}|U_j|\,d^2X
 \le C_\rho e^{-(2m-\rho)\max(|T|+\Sigma/2,Y/2)}.
\]
Here $|\mathcal N|$ is the area of the momentum ball. A fraction of the
diameter exponent absorbs the polynomial and integrates $X$.
For $T<0$ this already suffices. For $T\ge0$, if $\Sigma\ge\alpha T$
or $Y\ge 4T$ with $\alpha>0$ fixed, the maximum exceeds $T$
by at least a positive multiple of $T+\Sigma+Y$. Indeed, if $Y\ge4T$,
then $Y/2-T\ge Y/4$, and if $\Sigma\ge\alpha T$ and $Y\le4T$, then
$\Sigma/2$ is at least a fixed multiple of $T+\Sigma+Y$. In the first
case we also use that the maximum exceeds $T$ by at least $\Sigma/2$.
Choose $\rho$ small.
The bound for the subtracted term also gives \eqref{eq:remaindertv}
in this region.

In the remaining region choose $\alpha$ so small that
$E_*(1-\alpha/2)>2m$. We take $T$ so large
that $(1-\alpha/2)T\ge4$. Then $T\ge\Sigma/2+4$ in this region, and the two
slabs are disjoint. With
$a=|s|/2+2$, $a'=|s'|/2+2$ the covariance of the two products
is the matrix element between $V_a$ and $V_{a'}$ with time
$T-a-a'$ and spatial shift $X$. Its low-energy part is exactly
\eqref{eq:lowtime}. By Proposition~\ref{prop:oddspectrum} the rest
has spatial Fourier total variation at most
$C e^{-E_*(T-\Sigma/2-4)}$. The two crossing products to be removed from
this covariance obey the same estimate with $2M$ in place of $E_*$:
each is a matrix element in the tensor product of two single-field
spaces, with the same gap between slabs, the same joint translation
and uniformly bounded endpoint vectors. Since $\Sigma+Y\le(\alpha+4)T$,
these estimates imply \eqref{eq:remaindertv} with possibly smaller
$\epsilon$. Bounded $T$ in this region causes no difficulty.

We transform $\mu$ in $y,y'$ with the signs in \eqref{eq:paircoords}
and call the resulting measure $\nu$. We transform $D_T$ in $T,y,y'$
with the stated weights to obtain $\mathcal R$. These integrals are absolutely
convergent in total variation in the asserted neighborhoods by the
preceding estimates. Measurability follows also directly from norm
continuity of the translated smear vectors, using locally fixed
admissible $a$ for $V_{\rm low}$, and dominated convergence for the $X$
integrals. For real momenta and $\operatorname{Re}z<2m$ near $2m$,
the positive half-line transform of the removed term gives precisely
the integral in \eqref{eq:Jcauchy}. Differentiation under the
integrals proves the holomorphy and the estimates.
\end{proof}

In particular one may substitute relative momenta depending on
$P$ in a smaller polydisk. Expand in the relative variables there
and multiply each coefficient measure by the corresponding bounded
monomial in the substituted functions. Cauchy estimates give absolute
convergence in total variation, locally uniform also for holomorphic
auxiliary parameters. For real total momentum the original absolutely
convergent transform is a continuous density wherever the exponential
weight is strictly inside the convergence region. This is where
individual values of $P$ can be used.

\section{From the Euclidean transform to scattering}
\label{sec:reduction}

We show that vanishing of connected scattering for the spin particle
would force the Euclidean transform of the four-point function of $j$
to vanish
at forward points just below threshold. The proof uses a spatial
momentum packet for the center of mass throughout the passage across
the cut.

The reduction of scattering amplitudes to correlation functions is due to
Lehmann, Symanzik and Zimmermann \cite{LSZ}, and Hepp
\cite{Hepp} derived it from the Wightman axioms. Eckmann and Epstein
\cite{EE} connect time-ordered products with Euclidean functions. We need
a version which starts from Euclidean data at fixed relative times,
because the strict sign in Proposition~\ref{prop:strict} is Euclidean,
and in which the total momentum remains the variable of a measure. We
therefore carry out the reduction directly.

\subsection{Inverting the external derivatives}
Let $F(z,P;s,k;s',k')$ be the same transform as $J$ in
Proposition~\ref{prop:fixedisk}, with the connected four-point
function of $\psi$ in place of that of $j$. Thus the transform weight is
\[
 e^{zT-iP\cdot X+ik\cdot y-ik'\cdot y'} .
\]
Use primes for the second pair and write for the first pair
\[
 p_1=P/2+k,\quad p_2=P/2-k,\quad
 \omega_i=(m^2+p_i\cdot p_i)^{1/2},\quad
 \Omega=\omega_1+\omega_2,\quad \delta =(\omega_1-\omega_2)/2 .
\]
The square roots near rest are positive on real momenta and the
complex dot product is bilinear. In the sequel $P$ is real and small.

For $0<z<2m$ the transform $F$ exists, at least distributionally
in spatial variables and relative times. Indeed the absolute value
of the unsmeared cumulant is bounded by twice the product
$G(x_1-x_3)G(x_2-x_4)$ of two crossed covariances, by
\eqref{eq:pairmajorant}. The same estimate after integration
against the absolute values of the four compact smearings applies also
to any fixed finite number of derivatives, placed on the smearings.
A smeared covariance is bounded by $C e^{-m|t|}$ at time difference $t$,
uniformly in space, by the mass gap and local integrability.
The sum of the two absolute time differences in a crossed product is
at least $2|T|$. Thus after the $T$ integration we have a tempered
distribution even jointly in the remaining variables.

Fix $s,s'>2$, so that both are larger than twice the time radius of the
smearing. They stay fixed from now on, and we do not display them in the
function $A$ below.
We use a small complex disk about $2m$ for $z$. By a Cauchy integral
in this disk we mean a term
\begin{equation}\label{eq:lszcauchy}
 \int_{[2m,E_*]}\frac{d\mu(\lambda,P)}{\lambda-z}
\end{equation}
with a finite complex measure $\mu$ locally in $P$, not to be confused with
the measure $\mu$ of Section~\ref{sec:fixedisk}, interpreted as a measure
in $P$ for each $z$ off the cut. Extra holomorphic parameters will be
understood in the total variation norm.

The next lemma separates the free motion from the interaction. The two
factors $1/(\Omega-z)$ and $1/(\Omega'-z)$ are the free motion of the
incoming and of the outgoing pair, and $A$ is what remains. On the shell, $A$
will turn out to be the connected scattering amplitude above the threshold,
and below the threshold it is the Euclidean integral of
Section~\ref{sec:bound}, in both cases up to a nonzero factor.

\begin{lemma}\label{lem:lszdouble}
For real momenta near zero, $F$ continues from below threshold as
\begin{equation}\label{eq:lszdouble}
 F=\frac{A(z,P;k,k')}{(\Omega-z)(\Omega'-z)} .
\end{equation}
Here $A$ is a holomorphic term plus a Cauchy integral, both holomorphic
in $k,k'$ in a fixed complex neighborhood of zero. On the shell
$\Omega=\Omega'=z$, initially below threshold,
\begin{equation}\label{eq:lszshell}
 A=\frac{e^{-\delta s-\delta's'}}{16\omega_1\omega_2\omega'_1\omega'_2}
 \int_{\mathbb R^2} e^{\delta u+\delta'v} J(z,P;u,k;v,k')\,du\,dv .
\end{equation}
\end{lemma}
Below threshold the shell $\Omega=\Omega'=z$ contains only complex
relative momenta, for example $P=0$ and $k=k'=i\kappa e$ with
$\kappa=(m^2-z^2/4)^{1/2}$ and a unit vector $e$. There
\eqref{eq:lszshell} is understood through the holomorphy of $A$ and $J$
in $k,k'$.
\begin{proof}
The first two Klein--Gordon factors become
$\omega_1^2-(\partial_s-z/2)^2$ and
$\omega_2^2-(\partial_s+z/2)^2$. The two primed factors have the same
form. This follows by differentiating the times
$t_1,\ldots,t_4=-T/2-s/2,-T/2+s/2,T/2+s'/2,T/2-s'/2$
modulo common translation. For example, $T=(t_3+t_4-t_1-t_2)/2$ and
$s=t_2-t_1$ give
$\partial_{t_1}=-\tfrac12\partial_T-\partial_s$, which becomes
$z/2-\partial_s$ after the transform.
For real spatial momenta and $0<z<2m$
all four symbols in the relative time Fourier variables are invertible
on tempered distributions, locally in the momenta. The inverse for one
pair is convolution in $s$ by
\[
 K_z(r)=\frac1{4\omega_1\omega_2}\int_{\mathbb R}
  e^{z(r-a)/2-\omega_1|r-a|-za/2-\omega_2|a|}\,da .
\]
Put $L_z=(\Omega-z)K_z$. For $a<\min(0,r)$ the integral before the
prefactor equals
\[
 \frac{\exp((z/2-\omega_1)r+(\Omega-z)\min(0,r))}{\Omega-z}.
\]
For $a>\max(0,r)$ the denominator is $\Omega+z$. The middle interval
has length $|r|$. Consequently $L_z$ is holomorphic jointly near
$(2m,0,0)$ in $(z,P,k)$, with bound $C(1+|r|)e^{\epsilon |r|}$
for any prescribed small $\epsilon>0$ upon shrinking the neighborhood.
At $z=\Omega$ it equals $e^{-\delta r}/(4\omega_1\omega_2)$.
It follows that
\[
 A=\int_{\mathbb R^2} L_z(s-u)L'_z(s'-v)
              J(z,P;u,k;v,k')\,du\,dv .
\]
Proposition~\ref{prop:fixedisk} supplies exponential decay in $u,v$.
An analytic factor multiplying a Cauchy integral can be evaluated at
$z=\lambda$ inside that integral, leaving a holomorphic divided
difference. Here one first shortens the integration interval to an
initial segment inside the disk, absorbing the remaining part into
the holomorphic term and working on a smaller disk. This proves the
claim, including \eqref{eq:lszshell}.
\end{proof}

\subsection{Ordered pairs as scattering sources}
We take spatial test transforms with $e^{-ip\cdot x}$ and the
Minkowski time transform with $e^{iet}$. Inner products are linear
in their second entry. In the reflection Hilbert space let
$Y_s(f)$ be the vacuum-subtracted pair of $\psi$ smears at depths
$t_0+s/2,t_0-s/2$ from the reflection plane, with spatial test of
transform $f(P,k)$ on the two centers. We choose
$t_0>1+\max(s,s')/2$ and use the same $t_0$ for $s'$. Since the smearing
has radius one and $s,s'>2$, both pairs then lie strictly on their
respective sides, and the two smears of each pair do not overlap in
time. We take $f$ smooth, supported in small compact momentum
patches with disjoint velocities for the two particles. In the free
two-particle space write $I(h)$ for the symmetric product packet
created with profile $h$ by the part of the spin field that creates the
particle of mass $m$.
Thus its scalar product is the sum of the direct and exchanged
contractions with one-particle measures
$Z\,d^2p/((2\pi)^2 2\omega(p))$. This convention uses the particle which
the spin field creates, even if there are other particles of the same mass.
Write $W_+$ and $W_-$ for the outgoing and incoming isometries
of \cite[Proposition~5.4]{Goel211}, respectively.

The next lemma says that an ordered Euclidean pair, moved far in real
time, becomes a pair of free particles. 
\begin{lemma}\label{lem:lszsource}
For a smooth energy cutoff $\eta$ supported sufficiently close to $2m$,
\[
 \lim_{\tau\to\pm\infty}
 e^{i\tau H}\eta(H)Y_s(e^{-i\tau\Omega} f)
 = W_\pm I\big(\eta(\Omega)e^{-t_0\Omega-\delta s} f\big)
\]
in norm.
\end{lemma}

Appendix~\ref{app:source} contains the proof, and its idea is as
follows. The pair corresponds to two Wightman fields acting on the
vacuum, and its depths become an exponential factor in the energies which
the two fields add. The field that acts
first adds at least the energy $m$, and $\eta$ keeps the total energy close
to $2m$, so the other field adds at most slightly more than $m$. The part
where it adds less than $m$ would vanish if this field acted first, and
therefore this part is a commutator. The phase $e^{-i\tau\Omega}$ sends the
two fields along different velocities, so the commutator decays faster than
any power of $|\tau|$. In what is left both energies are close to $m$, and
only the lightest particle contributes. On each field we can then set the energy equal to
$\omega_i$, which leaves the factor $e^{-t_0\Omega-\delta s}$. What
remains is the packet construction of \cite[Sec.~5.4]{Goel211}.

\subsection{The physical boundary}
We give the reduction with energy cutoffs strictly above
threshold. Let $I_0$ be a short compact interval just above $2m$
in the disk of Lemma~\ref{lem:lszdouble}, and restrict to a small ball
of $P$ with $E^2-|P|^2>4m^2$ throughout $I_0$. We can use
$\Omega$, $\Omega'$ and two angles as independent coordinates in
the two relative momenta near this energy interval. Explicitly, for an
energy variable $\zeta$ put
\begin{equation}\label{eq:lszboost}
\begin{aligned}
 w(\zeta,P)&=(\zeta^2-|P|^2)^{1/2},\\
 K(\zeta,P,n)&=\left(1+\frac{PP^{\mathsf T}}
                 {w(\zeta,P)(\zeta+w(\zeta,P))}\right)
                 \left(\frac{w(\zeta,P)^2}{4}-m^2\right)^{1/2}n
\end{aligned}
\end{equation}
for $n$ on the unit circle. The identity matrix is denoted by $1$.
This is the spatial half-difference of the two momenta obtained by
boosting a rest pair to total momentum $(\zeta,P)$. In particular
$\Omega(P,K(\zeta,P,n))=\zeta$. The inverse boost recovers $n$ smoothly,
so the Jacobian is smooth and positive in these coordinates, with
the angles taken in local charts. All supports can be restricted to
products of such patches with disjoint velocities within each pair.

For fixed directions $n,n'$ and $\operatorname{Im}z>0$, define the
measure in $P$
\[
 \mathcal A(z,P;n,n')=
 A\big(z,P;K(z,P,n),K(z,P,n')\big),
\]
continuing the positive square roots from $I_0$ through the upper
half-disk. Here and below shrink the disk and momentum ball to stay
inside the fixed complex neighborhoods. This substitution is defined
by Taylor series in $k,k'$ in total variation, with the $P$-dependent
factors multiplying the coefficient measures. On every smaller
polydisk the series is absolutely summable, including fixed numbers of
derivatives in its analytic arguments. The boundary on the interior
of $I_0$ is obtained by substituting $K(E,P,n),K(E,P,n')$ into
$A(E+i0,P;\cdot,\cdot)$. Indeed the square roots are regular there,
and the boundary formula for \eqref{eq:lszcauchy} is just the
one-dimensional Cauchy formula in distributions. The Taylor series
converges also in these distributional formulas, by a finite test
seminorm bound uniform on smaller disks. In particular, replacing
a smooth test factor at $E+i\epsilon$ by its limit at $E$ is legitimate
when it converges with all the required derivatives.

\begin{proposition}\label{prop:lszphysical}
If the connected two-to-two scattering of the spin-created lightest
particle vanishes, the upper boundary of $\mathcal A$ vanishes on
the interior of $I_0$ and the small momentum ball, for every $n,n'$.
\end{proposition}
\begin{proof}
Take a real smooth cutoff $\eta$ supported in the interior of $I_0$
and use packets $f,g$ as in Lemma~\ref{lem:lszsource}. Define
\[
 [F](E)=\frac{F(E+i0)-F(E-i0)}{2\pi i}.
\]
With angular and momentum restrictions as above, consider
\begin{equation}\label{eq:lszlimit}
 \frac{1}{(2\pi)^6}\left\langle [F](E),\
 \eta(E)^2 e^{-2t_0E}\,\overline{g(P,k')}\,f(P,k)
        e^{i\tau(\Omega+\Omega'-2E)}\right\rangle ,
 \qquad \tau\longrightarrow+\infty .
\end{equation}
The bracket integrates $E,P,k,k'$ with the Fourier distribution
convention, without conjugating the test. We evaluate the limit in two
ways. By the spectral theorem it is the connected scattering amplitude of
the two packets, and by \eqref{eq:lszdouble} it is, up to a nonzero factor,
the boundary value of $\mathcal A$ tested with them.

First, after spatial testing the positive $T$ tail for $T>2t_0$ is
\[
 \langle Y_{s'}(g),e^{-(T-2t_0)H}Y_s(f)\rangle
\]
minus the two crossed pairings. Here we have first reflected all four Euclidean times, so that the pair in
the past becomes the second vector of the scalar product. This changes
neither the real cumulant nor the spatial coordinates. Vacuum subtraction removes
the within-pair product. In spatial Fourier inversion the incoming
test contributes $e^{ik\cdot y}$, the conjugate outgoing test
$e^{-ik'\cdot y'}$. Integrating the common translation identifies
the two total momenta, leaving $e^{-iP\cdot X}$ and the factor
$(2\pi)^{-6}$ in \eqref{eq:lszlimit}.
The crossed pairings are the analogous free symmetric tensor product
of the one-spin vectors, with energy the sum of the two one-spin
energies. This holds for the full one-spin space with all its masses.
The transform for $T\le2t_0$ is holomorphic near $2m$ by the negative
time bound. Integration on $T>2t_0$ gives the resolvent
$e^{2t_0z}(H-z)^{-1}$ between the indicated vectors and the corresponding
free term. These descriptions agree with \eqref{eq:lszdouble} on both
sides by continuation from below $2m$, as distributions after spatial
testing. Thus $e^{-2t_0E}[F]$ in \eqref{eq:lszlimit} gives exactly the
difference of the two spectral measures. The identity for tensor tests
extends to joint tests by continuity, or one can first fix $\tau$
and use the indicated product of spatial tests and a test of $E$.

The phase in \eqref{eq:lszlimit} is
$e^{i\tau(\Omega'-E)}e^{i\tau(\Omega-E)}$, with one factor for each
packet. It therefore gives the scalar product
\[
 \big\langle e^{i\tau H}\eta(H)Y_{s'}(e^{-i\tau\Omega'}g),\
   e^{-i\tau H}\eta(H)Y_s(e^{i\tau\Omega}f)\big\rangle
\]
of the outgoing approximant for $g$ and the incoming one for $f$,
minus their free counterpart. Choose $I_0$ sufficiently close to
threshold that only the mass-$m$ components survive in the free term.
The factor on each free pair is exactly $e^{-t_0\Omega-\delta s}$ or its
primed version. By Lemma~\ref{lem:lszsource} the limit is
\[
 \langle W_+ I(g_0), W_- I(f_0)\rangle
       -\langle I(g_0), I(f_0)\rangle ,
 \quad f_0=\eta(\Omega)e^{-t_0\Omega-\delta s}f,\quad
 g_0=\eta(\Omega')e^{-t_0\Omega'-\delta's'}g .
\]
It is zero by the hypothesis.

Second, change variables to $\Omega,\Omega',n,n'$. In these coordinates the
boundary of \eqref{eq:lszdouble} is the product of the boundary of
$A$ and the two distributions
$(\Omega-E\mp i0)^{-1}(\Omega'-E\mp i0)^{-1}$. Put $r=\Omega-E$ and
$r'=\Omega'-E$. In the coordinates $E,r,r'$ the singular factors act in
independent variables. More explicitly, expand $A$ in $k,k'$ as above. Its
coefficient distributions act in $E,P$ only. The other factors act
in $r,r'$ only, and all coordinate factors and Jacobians are smooth.
Passing to the boundary in those tensor products proves the formula.

For a smooth compactly supported test $a$,
\[
 \int e^{i\tau r}\frac{a(r)}{r-i0}\,dr
   =2\pi i\,a(0)+O_N(\tau^{-N}),\qquad
 \int e^{i\tau r}\frac{a(r)}{r+i0}\,dr=O_N(\tau^{-N}).
\]
These follow by the Fourier transform of the half-line, with errors
controlled by finitely many test seminorms. They apply successively
in $r$ and $r'$, uniformly after any fixed number of test
derivatives in $E,P$ at fixed $r,r'$ and angles. Since the phase is
$e^{i\tau(r+r')}$, the oscillation is
then independent of $E,P$. Bounds on the coefficient series on a
slightly larger polydisk justify summation after these operations.
At the upper boundary each of the two factors contributes $2\pi i$, and
the lower boundary contributes nothing in the limit. Since the jump
$[F]$ contains the factor $1/(2\pi i)$, the result is the pairing of
$\mathcal A(E+i0,P;n,n')$ against the test in
\eqref{eq:lszlimit} at $\Omega=\Omega'=E$, with both Jacobians and the
nonzero factor
\[
 \frac{1}{2\pi i}\,\frac{(2\pi i)^2}{(2\pi)^6}=\frac{2\pi i}{(2\pi)^6}.
\]

Consequently this pairing vanishes for all the packets. On smaller
patches choose $\eta$ equal to one on the energy interval of interest.
Restricted packet products span a dense space of smooth tests there. In the displayed coordinates one can prescribe arbitrary compact
profiles in $(E,P,n)$ and $(E,P,n')$, and use a cutoff equal to one
on the common support for the repeated variables. Tensor approximation
then applies. The remaining scalar weights are smooth and nonvanishing.
The boundary distribution depends smoothly on both angles, so the
conclusion holds at each pair of directions, including equal directions.
\end{proof}

\subsection{Returning below the threshold}\label{sec:return}
We now bring the two halves of the proof together. Suppose that connected
scattering vanishes. Then $\mathcal A$ has boundary value zero just above
$2m$, by Proposition~\ref{prop:lszphysical}. We show that $\mathcal A$ must
then also vanish just below $2m$. There, however, it is at $P=0$ a
nonzero multiple of the Euclidean integral, which is strictly negative by
Proposition~\ref{prop:strict}.

Fix a smooth test of $P$ supported in the indicated ball and take
$n=n'=e$ with $e$ a unit vector. If connected scattering vanished,
the scalar holomorphic function obtained by testing $\mathcal A$
would have zero distributional boundary on an open interval.
Near an interior point this function is the sum of
a holomorphic function and a Cauchy integral of a finite measure. In \eqref{eq:lszcauchy} one can again freeze the analytic factors
at $\lambda$ on a shorter interval. The function is locally integrable
up to the real axis since $1/|\lambda-z|$ is locally integrable
in the plane, uniformly for bounded $\lambda$. Extend it by zero
below that interval. Its distributional $\bar\partial$ vanishes
by integration from height $\epsilon$ and the zero boundary value.
In this integration the test at height $\epsilon$ can be replaced
by the real test with error $O(\epsilon(1+|\log\epsilon|))$ by the
Cauchy formula. Thus the extension is holomorphic, for instance by
Weyl's lemma applied to its Laplacian. The identity theorem forces
vanishing throughout the upper half-disk.

We continue to any real $z<2m$ sufficiently close to $2m$. For real $P$
the branch point of $K(z,P,e)$ is $(4m^2+|P|^2)^{1/2}\ge2m$, so it lies to
the right of $z$. Here the
chosen square root in \eqref{eq:lszboost} has positive imaginary part
and the continued transform is regular. When $z$ is close to $2m$, the
relative momentum $K(z,0,e)$ is small and stays in the fixed neighborhood
of Lemma~\ref{lem:lszdouble}. The vanishing holds for all
the $P$ tests. At this fixed $z$ we may shrink the momentum ball once
more, and it is now legitimate to evaluate at $P=0$. The right side of
\eqref{eq:lszshell} is given there and nearby by the absolutely
convergent Euclidean integral of Lemma~\ref{lem:margin}, since the
relative time weights and all momenta vary continuously. We do not need
this convergence uniformly up to $z=2m$. Equivalently
one can continue in the relative momenta from real values by dominated
convergence along the segment to the indicated point, using convexity
of the domain of absolute convergence. At $P=0$ we have
$\delta =\delta'=0$ and $K(z,0,e)=i\sqrt{m^2-z^2/4}\,e$. The nonzero factor in
\eqref{eq:lszshell} would then give
\[
 \int_{\mathbb R^2} J(z,0;u,i\sqrt{m^2-z^2/4}\,e;
                            v,i\sqrt{m^2-z^2/4}\,e)\,du\,dv=0,
\]
contrary to Proposition~\ref{prop:strict}. This proves nonvanishing of
connected two-to-two scattering and hence distinguishes the two
isometries.

\begin{corollary}\label{cor:lszangles}
In every open energy interval sufficiently close to $2m$ from above,
every ball about $P=0$, and every pair of nonempty open arcs for the
incoming and outgoing rest-frame directions, there are packets with
nonzero connected scattering and these energy, momentum and direction
restrictions. In particular one can take the arcs disjoint even modulo
the antipodal map, so the free scalar product vanishes.
\end{corollary}
\begin{proof}
Choose $I_0$ inside the given interval and shrink the momentum ball
as above. Vanishing for every such packet implies vanishing of the
boundary on the two arcs by the proof of
Proposition~\ref{prop:lszphysical}. After testing in $E,P$ the boundary
is real analytic in the two angles. Analyticity in the scattering angle
is a classical fact \cite{Lehmann}, and here we can see it directly.
Indeed the unit directions
$(\cos\theta,\sin\theta)$ extend to a complex strip, and on each
compact physical patch a sufficiently small strip keeps the substitutions
in the smaller polydisk, with the same bounds on test derivatives.
The Taylor series argument thus gives a holomorphic function there.
Uniqueness on the connected angular torus gives vanishing in all
directions, which was just excluded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:lszangles} gives two-particle packets over $\mathcal K$
with nonzero connected scattering, and with total momentum, energy and
directions as prescribed in the theorem. The arcs restrict the profiles
before symmetrization. Since the two particles are identical, a relative
direction and its opposite describe the same state, which is the sense of
directions in the theorem.
\end{proof}

\section{Discussion}\label{sec:discussion}

We have shown that the incoming and outgoing maps of the three-dimensional
Ising limit differ, and that this difference appears as a
change of direction. The Ising model enters mainly in two places. The inequality in
Section~\ref{sec:bound} gives the strict sign, and it needs a ferromagnet
at zero field. The transfer matrix in Section~\ref{sec:oddthreshold} gives
the mass spectrum below $3m$. Apart from the strict sign,
our
arguments in Sections~\ref{sec:fixedisk} and~\ref{sec:reduction} rely on the Ising
model only through this spectrum, the decay in Lemma~\ref{lem:productgap}, the pair
bound~\eqref{eq:pairmajorant}, and the moment bounds, reconstruction and
scattering states of~\cite{Goel211}. We therefore expect the same method to apply
to other scalar theories with these properties.

\subsection*{The strength of the interaction near the threshold}
Our proof only needs that the bound of Proposition~\ref{prop:strict} is
strict. How good is it when $z$ is close to $2m$? Take $q$ as in
Proposition~\ref{prop:strict}, together with the pairings $12|34$ and $14|23$. At the end of
Section~\ref{sec:bound} we found that
\[
 \mathcal B(q)=4B(0)+2B(2\kappa)+2B(z).
\]
As $z\uparrow2m$ we have $\kappa\to0$, so only the last term grows. By
\eqref{eq:yukawapole}, and since $G^2$ is locally integrable,
\[
 B(z)=\frac{Z^2}{16\pi^2}\int_{\R^3}
        e^{a\cdot x}\,\frac{e^{-2m|x|}}{|x|^2}\,dx+O(1)
     =\frac{Z^2}{8\pi z}\log\frac{2m+z}{2m-z}+O(1),
 \qquad |a|=z .
\]
Therefore $\mathcal B(q)=\frac{Z^2}{8\pi m}\log\frac{4m}{2m-z}+O(1)$, and
Proposition~\ref{prop:strict} gives
\begin{equation}\label{eq:thresholdbound}
 \limsup_{z\uparrow2m}\ \log\frac{4m}{2m-z}\ \mathcal L_qU_j
 \ \le\ -16\pi m Z^2 .
\end{equation}
The number $\mathcal L_qU_j/Z^2$ is the forward amplitude in the usual
normalization, continued below the threshold. By~\eqref{eq:thresholdbound} it
cannot vanish faster than
$1/\log\frac{4m}{2m-z}$ as $z$ increases to $2m$. We conjecture that this is the
true rate, and that the constant is twice as large.

\begin{conjecture}[Threshold law]\label{conj:threshold}
With $q=q(z)$ as in Proposition~\ref{prop:strict},
\[
 \lim_{z\uparrow2m}\ \log\frac{4m}{2m-z}\ \mathcal L_qU_j=-32\pi mZ^2 .
\]
\end{conjecture}

The right side does not depend on any detail of the interaction. The reason
is specific to two space dimensions. Chadan, Khuri, Martin and
Wu~\cite{CKMW} derived from analyticity, unitarity and a smoothness
assumption that the $S$-wave
phase shift of a massive theory in this dimension either behaves like
$\pi/(2\log(k/m))$ when the relative momentum $k$ tends to zero, or vanishes
at least as fast as $k^2$. In our normalization, and continued below the
threshold, the first case is Conjecture~\ref{conj:threshold}. Bros and Iagolnitzer~\cite{BI} obtained the
logarithmic law for weakly coupled models, and their general analysis leads to the same two
cases. For the Ising limit, the bound~\eqref{eq:thresholdbound} is evidence against
the second case. What is still missing, above all, is unitarity in the two-particle
region (Open Question~\ref{oq:complete}).

A related logarithm is known on the lattice. For the three-dimensional Ising model at
fixed $\beta<\beta_c$, Ott and Velenik~\cite[Theorem~1.2]{OV} proved that the
covariance of two even spin products at distance $n$ in a fixed direction is of order
$e^{-2\nu n}/(n\log n)^2$, where $\nu$ is the decay rate of the spin correlation in
this direction. They trace the logarithm to two random paths that must not meet.

\subsection*{The particles below the first thresholds}
Proposition~\ref{prop:oddspectrum} still allows odd masses between $m$ and
$3m$, which could accumulate only at $3m$. We expect none.

\begin{conjecture}[One odd particle]\label{conj:one}
Below $3m$, the odd sector consists of a single mass shell. It has mass
$m$ and multiplicity one.
\end{conjecture}

The negative sign in Proposition~\ref{prop:strict} is the sign of a
repulsive force, and by Proposition~\ref{prop:oddspectrum} two of the lightest
particles have no bound state of mass below $2m$. Both facts argue against a
three-particle bound state. For the
$\varphi^4$ model, Glimm and Jaffe~\cite{GJ} excluded bound states of three
particles under additional assumptions on the vertex functions. If the
conjecture holds, then $Q=1$ in Section~\ref{sec:productgap}.

\begin{openquestion}[Completeness]\label{oq:complete}
Is every even state of mass slightly above $2m$ a scattering state of two
lightest particles?
\end{openquestion}

Jaffe and Witten~\cite{JW} describe asymptotic completeness as a
fundamental open problem for nonlinear quantum field theories. Here
a natural first step is a small energy interval above $2m$, where only two
particles are available. At higher energies one can ask whether collisions produce
new particles. Aks~\cite{Aks} gave a general
argument that scattering implies production, but we do not know whether its
assumptions hold here.

\begin{openquestion}[A cross section]\label{oq:crosssection}
Is the scattering amplitude just above $2m$ a continuous function of energy
and angle?
\end{openquestion}

Theorem~\ref{thm:main} concerns wave packets. A continuous amplitude would
give a cross section at each momentum, and one could then ask for
rigorous bounds on it at physical energies.

\begin{openquestion}[Magnetic field and low temperature]\label{oq:phases}
Do the lightest particles scatter when the magnetic field is not zero, and
in the ordered phase?
\end{openquestion}

With a magnetic field on the high-temperature side, the particles and both isometries
exist~\cite{Goel211}, but the inequality behind Section~\ref{sec:bound} requires zero
field, and we know of no substitute. In the ordered phase, numerical work finds a state of
mass about $1.8\,m$, interpreted as a bound state of two
particles~\cite{CHPZ}. Since the force should then be attractive, the sign
argument must change.

\appendix
\section{The lattice pair function in the scaling limit}
\label{app:pair}
We prove the convergence of the squared pair that was used in the proof
of Lemma~\ref{lem:fourrows}. The notation is as there. In particular,
$G_R(u)=(R^3/S)^2G_\beta(Ru)$ on mesh displacements, with
$0\le G_R(u)\le C(|u|+R^{-1})^{-p_+}$ for $|u|\le1$ and some $p_+<3/2$,
and the kernels are uniformly bounded on compact sets away from zero.

\begin{lemma}\label{lem:paircvg}
The lattice pair $G_\beta$ is nonincreasing in each absolute coordinate.
The piecewise constant interpolations of $G_R$ converge to $G$ almost
everywhere and strongly in $L^2_{\rm loc}(\R^3)$. The same holds for the
two-variable kernels $G_R(x-x')$ on compact sets.
\end{lemma}
\begin{proof}
The monotonicity is due to Messager and Miracle-Sol\'e \cite{MMS},
Hegerfeldt \cite{Hegerfeldt} and Schrader \cite{Schrader}. We include a
short proof for the infinite-volume state that we use. To compare
displacements differing by one step outwards,
reflect in the intervening half-integer plane. Insert an auxiliary
spin on each bond crossing the plane, using coupling $\beta'$ on both
halves with $\cosh(2\beta')=e^{2\beta}$. Summing out that spin restores
the original weight up to a constant. In a reflection-symmetric
free box condition on the auxiliary spins. The two halves are
independent with reflected laws. The difference between the nearer
and farther correlations is then the average conditional covariance
of two spins on the same side, nonnegative by positive association.
We take free exhaustion and use the coordinate reflections.

For the convergence, in each open octant squeeze the value at a
displacement between
averages on two small rectangular boxes on opposite coordinate sides
of it. These averages converge by distributional convergence of
the pair and local boundedness, using approximation of indicators.
Distributional convergence on differences follows by testing the
other translation coordinate with a smooth function of integral one.
At Lebesgue points the two limiting averages approach the same value.
The octant boundaries are null, and the local power bound dominates
the squares by a locally integrable function. This proves the claimed
convergence, also for the two-variable kernels on compact sets.
\end{proof}

\section{Proof of Lemma~\ref{lem:lszsource}}
\label{app:source}
The notation is that of Section~\ref{sec:reduction}.

\begin{proof}[Proof of Lemma~\ref{lem:lszsource}]
Use the reconstructed spin field with real-time test functions.
An ordered Euclidean pair at depths $0<a_2<a_1$, the first labeled
particle being the deeper one, corresponds to a product of two
Wightman fields with particle one on the right. Let $(e_i,p_i)$ be the
energy and the momentum that the field $i$ adds to the state. In these
transfer variables the multiplier of the pair contains
\[
 e^{-a_2(e_1+e_2)-(a_1-a_2)e_1}.
\]
For $a_1=t_0+s/2$ and $a_2=t_0-s/2$ the exponent is
$-t_0(e_1+e_2)-\tfrac s2(e_1-e_2)$, which equals $-t_0\Omega-\delta s$ at
$e_i=\omega_i$.
Precisely, multiply by the spatial test transform and insert smooth
cutoffs equal to one near the two half-lines $e_1+e_2\ge0$ and
$e_1\ge0$, respectively, vanishing below $-1$ in their arguments.
The result is Schwartz for the spatial tests here. The cutoffs leave
the vector unchanged by the spectral support of the product on the
vacuum. The identification follows by pairing against strict ordered
Euclidean tests. The displayed exponents are the two successive
Laplace factors in ordered continuation, and those tests are dense
by \cite[Sec.~5.1]{Goel211}. One can integrate this identity over
the compact external smearings, since $a_2,a_1-a_2$ stay uniformly positive.
Equivalently one can first use smooth averages of the depths and
then take the fixed-depth limit in these multipliers. Derivatives
of the original spin are always placed on the compact tests.

We take a small $h>0$ so that the energy windows used below meet
only the shell of mass $m$ in the one-spin spectrum for the momenta in
question. Restrict $\eta$ to $|e_1+e_2-2m|<h$. Tighten the cutoff
on $e_1$ to vanish below $m-h$ and equal one near $[m,\infty)$.
The last change uses the odd one-spin gap. Insert individual smooth
transfer cutoffs $\rho_i$ equal to one near $[m-h,m+2h]$ and supported
in $(m-2h,m+3h)$ in energy, with compact spatial cutoffs equal to
one near the patches. On the support of the original multiplier
we have $e_1\ge m-h$ and $e_1+e_2\le2m+h$. Hence wherever
$e_2\ge m$ we have
\[
 m-h\le e_1\le m+h,\qquad m\le e_2\le m+2h ,
\]
so both energies belong to $[m-h,m+2h]$, where $\rho_1$ and $\rho_2$
are equal to one. Hence the discarded
multiplier vanishes near the rightmost spectral support for the
reversed field order, and its vector is a smeared commutator.

With the phase $e^{-i\tau\Omega}$ this commutator is
$O_N((1+|\tau|)^{-N})$ in norm for every $N$. To see this, the fixed
joint multiplier is Schwartz with spatial frequencies in the
velocity patches. Inverse transformation and integration by parts
localize the real times to $o(|\tau|)$ in the sense that outside
any fixed small multiple of $|\tau|$ the Schwartz tails decay
rapidly. The spatial centers localize within a small multiple of
$|\tau|$ of $\tau$ times the respective velocities by nonstationary
phase. On the retained region the points are spacelike separated.
The discarded tails are negligible in every fixed Schwartz seminorm,
which suffices by temperedness of the four-point distribution.
This argument works for joint tests and also for the reversed order.

On the retained product remove the auxiliary spectral half-line
cutoffs by the original order's support, keeping $\eta$ and the
$\rho_i$. In the remaining smooth factors from the depths and
smearings we can set $e_1=\omega_1$ exactly, by the spectral theorem
on the rightmost vacuum vector. To see this, we write the difference of
the two multipliers as $(e_1-\omega_1)g_1$ with a smooth joint multiplier
$g_1$ and approximate $g_1$ by tensors. The factor $e_1-\omega_1$ gives
zero on the vector which the rightmost field creates from the vacuum,
since only the shell of mass $m$ meets the support of $\rho_1$ there, and a
null vector remains null when we apply the other field
\cite[Sec.~5.4]{Goel211}. We can then set $e_2=\omega_2$
with a rapidly decreasing error by commuting and commuting back. Here we
use that $g_1$ and the corresponding multiplier for $e_2$ do not depend on
$\tau$, which enters only through the phase.
These substitutions use the spectral measure, so no normal derivatives
of a mass-shell distribution enter. They hold first for tensor
multipliers and then for joint tests by continuity. The compact
smearings now each give one by the normalization of $b,Q$, and the
depth factors give $e^{-t_0\Omega-\delta s}$. The remaining
$\eta(e_1+e_2)$ acts as $\eta(H)$ and kills the vacuum.

What remains after translation by $e^{i\tau H}$ is exactly the packet
construction of \cite[Sec.~5.4]{Goel211}, with individual multipliers
$\rho_i e^{i\tau(e_i-\omega_i)}$. A compact space-time smear in that
construction can be included by dividing the transfer cutoff by its
nonvanishing Fourier transform on a sufficiently small patch.
For joint profiles use tensor approximation on disjoint velocity
rectangles. The commutator estimate in the differentiated product
bounds the Cook integral, that is, the time integral of the norm of the
derivative, uniformly by finitely many joint Schwartz
seminorms. The derivative of a single factor kills the vacuum when
moved to the right, leaving only this commutator. This proves continuity
of the limit on the joint tests. The isometries intertwine energy,
which proves the formula.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}